\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathrsfs}
\usepackage{booktabs,array,tabularx,multirow}
\usepackage[amsmath,thmmarks,framed]{ntheorem}
\usepackage{graphicx,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,shapes.geometric,decorations.pathreplacing}
\usepackage{fancyhdr,needspace,placeins}
\usepackage{microtype}
\usepackage{authblk}

\usepackage[numbers,square,comma,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{tcolorbox}
\tcbuselibrary{skins,breakable}

\definecolor{Ink}{HTML}{192F42}
\definecolor{Accent}{HTML}{285F64}
\definecolor{Copper}{HTML}{9F4923}
\definecolor{Rule}{HTML}{B6C8CB}
\newcommand{\PaperKeywords}{sparse polynomials, deterministic factorization, individual degree, arithmetic circuits, finite fields}
\usepackage[colorlinks=true,linkcolor=Accent,citecolor=Accent,urlcolor=Accent,
  linktoc=all,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Deterministic Factorization of Sparse Polynomials},
  pdfauthor={Xuda Ye},pdfsubject={Complete irreducible factorization over the rationals and prime fields},
  pdfkeywords={\PaperKeywords}}
\usepackage[all]{hypcap}
\usepackage{bookmark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:}\nobreak\nolinkurl{#1}}}

\numberwithin{equation}{section}
\theoremseparator{.}
\newtheorem{maintheorem}{Theorem}
\newtheorem{maincorollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\theorembodyfont{\normalfont}
\newtheorem{definition}[lemma]{Definition}
\newenvironment{proof}[1][Proof]{\par\medskip\noindent\textit{#1.}\ }{\unskip\nobreak\hfill\enskip\mbox{$\square$}\par\medskip}

\newcommand{\Le}{\leqslant}
\newcommand{\Ge}{\geqslant}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ord}{\operatorname{ord}}
\renewcommand{\subsectionmark}[1]{}
\AddToHook{cmd/thebibliography/after}{\setlength{\parfillskip}{0pt plus .62\linewidth}}

\tcbset{gi definition/.style={enhanced,breakable,lines before break=12,
  frame hidden,boxrule=0pt,sharp corners,colback=Accent!7,
  borderline west={1.2pt}{0pt}{Accent!68},
  boxsep=0pt,left=10pt,right=10pt,top=7pt,bottom=7pt,
  before skip=9pt,after skip=9pt,parbox=false}}
\tcolorboxenvironment{definition}{gi definition}
\makeatletter
\renewcommand{\maketitle}{%
  \begingroup
    \centering
    \vspace*{.012\textheight}%
    {\color{Ink}\fontsize{25}{30}\selectfont\bfseries\@title\par}
    \vspace{8pt}
    {\color{Accent}\rule{4em}{.7pt}\par}
    \vspace{9pt}
    {\@author\par}
    \vspace{8pt}{\@date\par}
    \vspace{18pt}
    \begin{minipage}{.90\textwidth}
      {\centering\large\bfseries\color{Ink}Abstract\par}
      \medskip
      We give deterministic algorithms for factoring a nonzero sparse
multivariate polynomial in $n$ variables with $s$ terms and
individual degree $d$ into irreducibles, returning a division-free
arithmetic circuit over the input field for each distinct factor,
its multiplicity and the overall scalar.
The bit complexity is $s^{O(d)}\poly(n,d,H)$ over $\Q$, where $H$
bounds the bit lengths of the reduced numerators and denominators
of the coefficients, and $s^{O_p(\log d)}\poly(n,d)$ over each fixed
prime field $\F_p$.
The circuits have unbounded fan-in, wire count and formal degree
polynomial in $n,s,d$, and depth $O(1)$ over $\Q$ or
$O(\log(2+nsd))$ over $\F_p$.

      \medskip
      {\raggedright\noindent\textbf{\color{Accent}Keywords}\quad\PaperKeywords.\par}
    \end{minipage}\par
    \vspace{10pt}
  \endgroup}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3.1ex \@plus -1ex \@minus -.2ex}{1.45ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.65ex \@plus -.85ex \@minus -.2ex}{1.15ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}}}
\renewcommand{\@makecaption}[2]{%
  \vskip\abovecaptionskip
  \begingroup
    \small
    \setbox\@tempboxa\hbox{\textbf{\color{Ink}#1.}\enspace #2}%
    \ifdim\wd\@tempboxa>\hsize
      \noindent\textbf{\color{Ink}#1.}\enspace #2\par
    \else
      \global\@minipagefalse
      \hbox to\hsize{\hfil\box\@tempboxa\hfil}%
    \fi
  \endgroup
  \vskip\belowcaptionskip}
\makeatother

\title{Deterministic Factorization\\of Sparse Polynomials}
\author{Xuda Ye}
\affil{Department of Mathematics, Purdue University}
\date{\today}

\begin{document}
\linespread{1.065}\selectfont
\thispagestyle{empty}
\maketitle
\pagestyle{fancy}

\section{Introduction}\label{sec:introduction}
An irreducible factor of a sparse polynomial can have many more
terms than the polynomial itself. The cost of factorization therefore
depends on the output representation. We give deterministic algorithms
that construct arithmetic circuits for the factors over $\Q$ and each
fixed prime field $\F_p$.

Let $s$ be the number of nonzero terms of the input polynomial $f$
in $n$ variables. Its \emph{individual degree} $d$ is the largest
exponent of any one variable in any term of $f$. We allow $n$ to
grow independently of $d$. All logarithms are binary unless a
base is indicated. In asymptotic bounds we abbreviate $\log(d+1)$
to $\log d$, including when $d=0,1$.

To see how the two output representations differ, consider the
following variant of an example of \citet{GK85}. For integers
$m\Ge1$ and $d\Ge2$, put
\begin{equation}\label{eq:gap-input}
 f=Y\prod_{i=1}^m(X_i-1)+\prod_{i=1}^m(X_i^d-1).
\end{equation}
Over every field $f$ has $s=2^{m+1}$ terms. Dividing by
$\prod_i(X_i-1)$ gives the irreducible factor
\begin{equation}\label{eq:gap-factor}
 h=Y+\prod_{i=1}^m(1+X_i+\cdots+X_i^{d-1}).
\end{equation}
It has $d^m+1=(s/2)^{\log_2 d}+1$ terms. When $d=2^k$, each
geometric sum is $\prod_{j=0}^{k-1}(1+X_i^{2^j})$, so repeated
squaring gives a circuit with $O(m\log d)$ operations. For $m=10$
and $d=16$, the expansion contains $2^{40}+1$ terms and this circuit
uses $30$ squarings, $39$ other multiplications and $41$ additions.

The expansion gives direct access to the monomials and their
coefficients. For repeated evaluation, a circuit can be used
directly. For example, a nonlinear optimization algorithm may
require the value and gradient of a polynomial constraint at each
trial point. A circuit with $L$ wires computes both in $O(L)$
arithmetic operations. After replacing the gates by binary gates,
a forward pass computes their values and a reverse pass applies
the chain rule once per wire.

\subsection{Main results}
For fixed $d$, we compute the complete irreducible factorization
in deterministic polynomial time over $\Q$ and each fixed $\F_p$.
The output consists of one circuit over the input field for each
distinct irreducible factor up to scalars, its multiplicity and
the scalar in the factorization. We count wires with multiplicity
and allow unbounded fan-in. The bit bounds include the cost of
writing the output.

\Needspace{12\baselineskip}
\begin{maintheorem}\label{thm:rational}
Let $f\in\Q[X_1,\ldots,X_n]$ be nonzero and given by its $s$ terms.
Let $d=\max_i\deg_{X_i} f$ and let $H$ be the maximum bit length of the
numerators and denominators of its coefficients in lowest terms. A deterministic
algorithm computes the complete irreducible factorization of $f$ over
$\Q$, including all multiplicities and the corresponding scalar.
Its bit complexity is
\begin{equation*}
                   s^{O(d)}\poly(n,d,H).
\end{equation*}
The algorithm returns each factor as a constant-depth division-free
circuit over $\Q$. Its size and formal degree are polynomial in $n,s,d$.
The scalar and all circuit constants have bit length $\poly(n,s,d,H)$.
\end{maintheorem}

\begin{maintheorem}\label{thm:prime}
Fix a prime $p$. Let $f\in\F_p[X_1,\ldots,X_n]$ be nonzero and given by
its $s$ terms, and let $d=\max_i\deg_{X_i} f$. A deterministic algorithm
computes the complete irreducible factorization of $f$ over $\F_p$,
including all multiplicities and the corresponding scalar.
Its bit complexity is
\begin{equation*}
                   s^{O_p(\log d)}\poly(n,d).
\end{equation*}
The algorithm returns each factor as a division-free circuit over
$\F_p$ of depth $O(\log(2+nsd))$. Its size and formal degree are
polynomial in $n,s,d$.
\end{maintheorem}

The constants
in $O_p$ may depend on $p$. The polynomial exponents in the
running times and the circuit bounds are absolute. In particular,
Theorem~\ref{thm:prime} returns each irreducible factor over
$\F_p$ even when $p$ divides its multiplicity.

Over $\Q$ the algorithm also runs in polynomial time in $n,s,d,H$
when the number of distinct exponents of each variable is bounded
by a constant (Lemma~\ref{lem:exponents}). Both algorithms
depend on the numerical value of $d$. Even for univariate binomials,
a polynomial bound in $\log d$ is impossible in general
(Lemmas~\ref{lem:length} and~\ref{lem:length-rational}).

The factor in \eqref{eq:gap-factor} gives a lower bound for writing expanded factors
(Lemma~\ref{lem:expanded}). Over $\Q$, adapting a construction
of \citet{BHS26} gives a single irreducible factor with
$s^{\Omega(d^{1/3}/\log d)}$ terms. In particular,
$s^{O(\log d)}\poly(n,d,H)$ bit operations cannot suffice for
expanded output (Lemma~\ref{lem:rational-expansion}).
Sparse interpolation converts our circuits to term lists with the
following bit bounds. We give the proof in Appendix~\ref{app:expansion}.

\begin{maincorollary}\label{cor:expanded}
Let $n\Ge2$. Under the respective hypotheses of
Theorems~\ref{thm:rational} and~\ref{thm:prime}, the complete
irreducible factorization, including multiplicities and the scalar,
can be computed deterministically with each factor given by its
nonzero terms. The number of bit operations is
\begin{equation*}
   \begin{cases}
    s^{O(d^2\log n)}\poly(n,d,H) & \text{over $\Q$,}\\
    s^{O(d^2\log n)}\poly(n,d) & \text{over each fixed $\F_p$.}
   \end{cases}
\end{equation*}
\end{maincorollary}

After removing the largest monomial divisor of $f$, we can combine
the factor circuits to list one circuit for each divisor up to scalars.
There are at most $s^d$ entries. Listing them takes
$s^{O(d)}\poly(n,d,H)$ bit operations over $\Q$ and
$s^{O(d)}\poly(n,d,p)$ over $\F_p$, uniformly in $p$
(Lemma~\ref{lem:enumeration}).

\subsection{Related work}
\citet{GK85} gave a randomized algorithm with polynomial dependence
on a supplied bound for the output sparsity. \citet{SV10} gave a
deterministic polynomial-time algorithm for multilinear inputs.
\citet[Theorem~6]{Vol17} treated individual degree at most two
in characteristic different from two with a square-root oracle.
For general $d$ and
$n\Ge2$, \citet[Theorems~1 and~2 and Remarks~1.2--1.3]{BSV20} proved that
every factor has at most $s^{O(d^2\log n)}$ terms and gave a
deterministic quasipolynomial-time algorithm for fixed $d$, apart
from the cost of univariate factorization.
Under the additional hypothesis that the Newton polytope of the
input or of the factor is invariant under all coordinate permutations, \citet[Theorem~1.4]{BHS26}
obtained the bound $(d+1)s^{O(d)}$. Their Theorem~1.3 gives examples
in characteristic zero with a factor having
$s^{\Omega(d^{1/3}/\log d)}$ terms.

In characteristic zero, \citet{Kal89} bounded the circuit size of
factors polynomially in the degree and circuit size of the input.
A sparse input of individual degree $d\Ge1$ has a depth-two
formula of size $\poly(n,s,d)$. In characteristic zero,
the construction of \citet[Theorem~1.2]{Oliveira15} increases
the depth by five,
giving depth-seven formulas of size $\poly((dn)^d,s)$ for its factors.
For rational polynomials of polynomially bounded degree given by
polynomial-size constant-depth circuits,
\citet[Theorem~5.2]{BKRSS25} gave a deterministic subexponential-time
factorization algorithm. \citet[Theorems~1.1 and~5.2]{BKRSST26}
proved closure under factorization for constant-depth circuits in
characteristic zero and obtained constant-depth output in the
rational factorization algorithm. Over a finite field of characteristic
$p$, their Theorem~1.3 gives a circuit over the algebraic closure
for $h^{p^{\nu_p(e)}}$ when $h$ has multiplicity $e$, where $\nu_p(e)$
is the $p$-adic valuation of $e$.

For bounded individual degree, two recent results give deterministic
algorithms for listing divisors. Here divisors are taken up to scalars
after removing the largest monomial dividing the input, and the bounds
omit the costs of field arithmetic and univariate factorization.
\citet[Theorems~1.9 and~1.12]{CS26} compute all divisors with at
most $s$ terms in time $\poly(n,d!,s^d)$. Their bound for complete
irreducible factorization is $\poly(n,s^{d^2\log n})$ for $n\Ge2$.
In characteristic zero or greater than $d$,
\citet[Theorem~1.1 and Remarks~1.2--1.4]{BKRS26} construct in time
$\poly(n,d!,s^d)$ a list of constant-depth circuits containing a
representative of every divisor. The circuits may use an extension
field, and the list may contain nondivisors. The authors ask how to
eliminate the extra entries and how to extend the result to small
characteristic \citep[Section~6]{BKRS26}. Their Theorem~1.7
allows the input to have higher individual degree than the factors
sought and returns a candidate list of polynomials.
Table~\ref{tab:outputs} distinguishes the output representations.

\begin{table}[!ht]
\centering
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.3}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
\textbf{Input and field} & \textbf{Output} & \textbf{Running time} & \textbf{Source}\\
\midrule
Sparse, any field & Expanded factors & $s^{O(d^7\log n)}$ & \citep{BSV20}\\
Sparse, any field & Expanded factors & $\poly(n,s^{d^2\log n})$ & \citep{CS26}\\
Sparse, any field & $s$-sparse divisors & $\poly(n,d!,s^d)$ & \citep{CS26}\\
Sparse, char.~$0$ or $>d$ & Candidate divisor circuits & $\poly(n,d!,s^d)$ & \citep{BKRS26}\\
\midrule
Sparse, $\Q$ & Factor circuits & $s^{O(d)}\poly(n,d,H)$ & Theorem~\ref{thm:rational}\\
Sparse, fixed $\F_p$ & Factor circuits & $s^{O_p(\log d)}\poly(n,d)$ & Theorem~\ref{thm:prime}\\
\bottomrule
\end{tabular*}
\caption{Deterministic factorization for $n\Ge2$ variables.
Rows one to four give algebraic bounds with the cost of univariate
factorization omitted. Rows three and four list divisors up to scalars after
monomial removal, with possible nondivisors in row four. The final two
bounds count bit operations.}
\label{tab:outputs}
\end{table}
\FloatBarrier

Excluding univariate factorization, Corollary~\ref{cor:expanded}
matches the $s^{O(d^2\log n)}\poly(n,d)$ field operations of
\citet[Theorem~1.12]{CS26} for expanded output.
After monomial removal, Lemma~\ref{lem:enumeration} lists all divisors
up to scalars by circuits of depth $O(1)$ over $\Q$ or $O(\log(2+nsd))$ over $\F_p$.

\subsection{Proof overview}
Remove variable factors to obtain $F$. Choose $\boldsymbol{\alpha}$
with $F(\boldsymbol{\alpha})\ne0$ so that the coordinate lines through
$\boldsymbol{\alpha}$ preserve degrees and distinct root counts.
We must group the line factors across axes.

Over $\Q$, for each pair of variables take the coefficients of $F$
in either variable and their derivatives in the other. Their Jacobian in
the remaining variables has rank at most $\min\{4(d+1),s\}$.
Retain the pair and the variables of a column basis. We test
root counts only from this section to its two lines. Logarithmic derivative
equations \citep{BHKS09,Lec10} group line factors, which we join
by edges. Jacobian relations extend the mixed derivative identity
and the product formula for coordinate ratios to all variables.
Each component product is independent of coordinate order. Taking
each coordinate last bounds its degree. Connectivity proves
irreducibility. On each line the component products have squarefree,
pairwise coprime restrictions of full degree, preserving root counts.

In characteristic $p$, Hasse derivatives and the simple-pole criterion
of \citet{Nie93,Nie94} give $\F_p$-linear equations for numerators
of fractions with denominator $F$ and poles of $p$-power order. By Frobenius, the
numerator exponents in the other variables are coordinatewise ceilings
of weighted sums. Choosing $p-1$ projected input vectors per base-$p$
digit of $d$ gives $s^{O_p(\log d)}$ candidates. Divisibility tests
isolate each factor's contribution and match it across axes. To test
specialization we sum fractions by root multiplicity. Merged
roots give a pole in the sum for their new multiplicity. On each line,
the factors of an irreducible $h$ are precisely those whose multiplicity
drops from $F$ to the numerator for $h$ at its least pole order. A Hasse derivative
of one group of input terms with common exponent residues gives
a simple-root equation with at most $s$ terms.

We lift simple roots by a formula of \citet{Fur67}. Coordinate
ratios cancel leading coefficients. Multiplying them as series in
one parameter, truncating through order $nd$ and setting the parameter
to one gives $h(\mathbf X)/h(\boldsymbol{\alpha})$ for each factor $h$.
To descend to $\F_p$ we take a nonzero coordinate of each
Frobenius orbit product in a basis over $\F_p$.

The paper is organized as follows.
Section~\ref{sec:preliminaries} gives the common circuit construction.
Sections~\ref{sec:rationals} and~\ref{sec:prime} prove
Theorems~\ref{thm:rational} and~\ref{thm:prime}, respectively.
Section~\ref{sec:output} treats divisor enumeration and output
size. Section~\ref{sec:conclusion} discusses fixed-parameter
tractability. Appendix~\ref{app:expansion} proves Corollary~\ref{cor:expanded}.

\Needspace{6\baselineskip}
\section{Reconstruction from coordinate lines}\label{sec:preliminaries}
An irreducible factor of a multivariate polynomial may split on every
coordinate line. To reconstruct it we use the factors of suitable
line restrictions together with sparse equations for their roots.
Lemma~\ref{lem:reconstruction} converts these data into a circuit
in any characteristic.

\subsection{Sparse representation and arithmetic circuits}
To compare the cost of reading a sparse polynomial with that of
writing its factor circuits, we specify how both are encoded.
Let $K=\Q$ or $\F_p$ and write $\mathbf X=(X_1,\ldots,X_n)$.
For $\mathbf a=(a_1,\ldots,a_n)\in\mathbb Z_{\Ge0}^n$ put
$\mathbf X^{\mathbf a}=\prod_{i=1}^n X_i^{a_i}$. Write $f_{\mathbf a}$ for the
coefficient of $\mathbf X^{\mathbf a}$ in $f$. The support of $f$
is $E(f)=\{\mathbf a:f_{\mathbf a}\ne0\}$. In terms of this set we have
\begin{equation*}
 f=\sum_{\mathbf a\in E(f)}f_{\mathbf a}\mathbf X^{\mathbf a},
 \qquad s=|E(f)|,\qquad d=\max_{\mathbf a\in E(f)}\max_{1\Le i\Le n}a_i.
\end{equation*}
We assume $n,s\Ge1$ and work with formal polynomials, even over
finite fields. We put $\deg 0=-\infty$. The sparse input lists the pairs
$(\mathbf a,f_{\mathbf a})$. Each exponent occupies
$\lceil\log(d+1)\rceil$ bits. Over $\Q$ we use reduced fractions with
positive denominators. An integer is encoded by a sign bit and its
binary magnitude, using one magnitude bit for zero. Over $\F_p$
we use least nonnegative residues in $\lceil\log p\rceil$ bits.
The table length in bits, excluding the binary header, is
\begin{equation}\label{eq:encoding}
  sn\lceil\log(d+1)\rceil+\sum_{\mathbf a\in E(f)}\mathrm{bits}(f_{\mathbf a}),
\end{equation}
where the length of a rational coefficient includes the length prefixes
and is $O(H)$. The header specifies $n,s,d$ and the field in
$O(\log(2+ns(d+1)))$ bits for a fixed field, with $O(\log p)$
additional bits when $p$ is part of the input. We write
$\ell_{\mathrm{in}}$ for the full bit length including the header
and $\poly$ for a polynomial bound with absolute exponents.

Complete factorization over $K$ means computing
\begin{equation*}
 f=c\prod_{j=1}^r g_j^{e_j},\qquad c\in K^\times,\qquad
 e_j\in\mathbb Z_{>0},
\end{equation*}
where the $g_j$ are pairwise nonassociate irreducibles in $K[\mathbf X]$.
The output gives a circuit for each chosen representative $g_j$,
its exponent $e_j$ in binary and the corresponding scalar $c$.
If $d=0$, set $M(f)=1$ and $F=f$ and return only $c=f$.
Otherwise put
\begin{equation}\label{eq:monomial}
  b_i=\min_{\mathbf a\in E(f)}a_i,\qquad
  \mathbf b=(b_1,\ldots,b_n),\qquad
  M(f)=\mathbf X^{\mathbf b},\qquad F=f/M(f).
\end{equation}
For each $b_i>0$ output the input $X_i$ as a depth-zero circuit
with multiplicity $b_i$. If $F$ is constant, set $c=F$ and stop.
Otherwise $s\Ge2$ and $E(F)$ is the translate of $E(f)$ by
$-\mathbf b$. By additivity of degree, every
variable absent from $F$ is absent from each of its factors.
Renumber the remaining variables as $X_1,\ldots,X_N$ and put
$d_i=\deg_{X_i}F$. Then $1\Le d_i\Le d$ and $N\Le n$. By total degree
there are at most $nd$ nonconstant factors counted with multiplicity.

We henceforth write $\mathbf X=(X_1,\ldots,X_N)$ for the remaining
variables. For a tuple $\mathbf x=(x_1,\ldots,x_N)$ and
$I\subseteq\{1,\ldots,N\}$, let $\mathbf x_I$ be the subtuple indexed
by $I$ in increasing order and let $\mathbf x_{-i}$ omit coordinate $i$.
We work over $k=\Q$ if $K=\Q$ and over a finite extension $k$ of
$\F_p$ if $K=\F_p$. Equality~tests count as field operations. Univariate factorization over $k$ returns the
distinct monic irreducible factors and their multiplicities.

A \emph{division-free arithmetic circuit} has variables and field constants
as inputs and addition and multiplication gates of unbounded fan-in.
The designated output may be an input. Size counts wires with
multiplicity. Depth is the maximum number of
gates on an input-to-output path, excluding the input. Formal degree
is one at inputs, the maximum at sums and the sum at products.
Formal degree bounds apply at every gate.

\subsection{Specialization and multiplicities}
In positive characteristic the multiplicity of a geometric root may
exceed the multiplicity of the corresponding irreducible factor.
For instance, $Y^p-X$ is irreducible over $k(X)$ but has a single
root of multiplicity $p$ over its algebraic closure.

Fix $Y=X_i$, write $\mathbf U=\mathbf X_{-i}$ for the remaining variables and let
$F=c\prod_h h^{e_h}$ be the irreducible factorization over $k$.
Geometric roots in $Y$ are taken over an algebraic closure of $k(\mathbf U)$.
For each $h$ of positive $Y$-degree, let $q_h$ be the largest power
of $p$ dividing all positive $Y$-exponents of $h$ in characteristic
$p$, and put $q_h=1$ in characteristic zero. Define
\begin{equation}\label{eq:weights}
       h(\mathbf U,Y)=\widehat h(\mathbf U,Y^{q_h}),\qquad \widehat h\in k[\mathbf U,Z],\qquad M_h=e_hq_h.
\end{equation}
We call $M_h$ the \emph{weight} of $h$ on the chosen axis. The quantities
$\widehat h,q_h,M_h$ all depend on this choice.

\begin{lemma}\label{lem:specialization}
For each $h$ of positive $Y$-degree, $\widehat h$ is irreducible and
separable in $k(\mathbf U)[Z]$. Each of the $\deg_Z \widehat h$ distinct roots
of $h$ has multiplicity $M_h$ in $F$. No two factors share a root.

If a specialization of some of the variables $\mathbf U$ preserves $\deg_Y F$,
it preserves the $Y$-degree of every factor. The new root
multiplicities are obtained by partitioning the multiset of old
multiplicities and adding within each part.
\end{lemma}
\begin{proof}
An irreducible $h$ of positive $Y$-degree is primitive in $Y$.
Gauss's lemma gives irreducibility over $k(\mathbf U)$ and keeps distinct
primitive factors nonassociate. A factorization of $\widehat h$ would give a
factorization of $h$ by substitution, and $\partial_Z\widehat h\ne0$ by the
choice of $q_h$. For each root $\gamma$ of $\widehat h$, the polynomial
$Y^{q_h}-\gamma$ is $(Y-\beta)^{q_h}$ for a unique $\beta$ over the
algebraic closure. This proves the assertions before specialization.

No factor can increase in degree, and their degrees counted with
multiplicity still add to $\deg_Y F$. Thus every degree is preserved.
List the roots of each specialized $\widehat h$ with repetition in an algebraic
closure of the remaining coefficient field. Its list has the same length
as before. Replace each entry by its unique $q_h$-th root and give it
weight $M_h$. Collecting equal entries, within and across lists, gives
the asserted partition.
\end{proof}

The proof applies to any polynomial of positive $Y$-degree, including
a specialization of $F$ divisible by a coordinate variable $X_j$.

We measure root multiplicities by Hasse derivatives. For a rational
function $R$ in $Y$, put \mbox{$D_Y^{[j]}R=[T^j]R(Y+T)$}, expanding over
the rational function field. Thus $D_Y^{[1]}=\partial_Y$ and
\mbox{$D_Y^{[j]}Y^b=\binom bjY^{b-j}$} for $b\Ge j$, with value zero for
$0\Le b<j$. Comparing coefficients gives
\begin{equation}\label{eq:hasse}
      D_Y^{[j]}(RS)=\sum_{a=0}^j D_Y^{[a]}R\,D_Y^{[j-a]}S.
\end{equation}
We write $D_i^{[j]}$ for $D_{X_i}^{[j]}$. The multiplicity of a root
$\beta$ of a nonzero polynomial $P$ is the least $j$ for which
$(D_Y^{[j]}P)(\beta)\ne0$.

\begin{definition}\label{def:center}
For $\boldsymbol{\alpha}=(\alpha_1,\ldots,\alpha_N)\in k^N$ and
$1\Le i\Le N$, restrict $F$ to the $i$-th coordinate line through
$\boldsymbol{\alpha}$ by setting
\begin{equation*}
 F_i(Y)=F(\alpha_1,\ldots,\alpha_{i-1},Y,\alpha_{i+1},\ldots,\alpha_N).
\end{equation*}
A \emph{separating center}
is a point $\boldsymbol{\alpha}$ with $F(\boldsymbol{\alpha})\ne0$ such that, for each $i$, $F_i$
has degree $d_i$ and has as many distinct geometric roots as $F$ in
$X_i$ over $k(\mathbf X_{-i})$. A \emph{label} on axis $i$ is a pair $(i,u)$
with $u$ a monic irreducible factor of $F_i$ over $k$. The \emph{weight} of $(i,u)$ is the multiplicity
of $u$ in $F_i$.
\end{definition}

At a separating center each part in Lemma~\ref{lem:specialization}
is a singleton. Thus each label $(i,u)$ belongs to a unique $h$,
characterized by $u\mid h(\boldsymbol{\alpha}_{-i},Y)$. Since $k$ is perfect,
$u$ is separable. Its multiplicity in the restriction of $h$ is $q_h$
and its multiplicity in $F_i$ is $M_h$. Every nonconstant factor has
at least one label, and there are at most $\sum_i d_i\Le nd$ labels.

To lift a root of $\widehat h$ it suffices to know a multiple of $\widehat h$ in
which that root is simple. The sparsity requirement in the next
definition concerns the multiple and places no restriction on $h$.

\begin{definition}\label{def:data}
The \emph{reconstruction data} at a separating center consist of the
partition of the labels by the irreducible factors $h$ of $F$ over
$k$, the multiplicity $e_h$ of each block, and the power $q_h$ on each
axis of that block. For each label $(i,u)$ of the block we also require
a polynomial $S(\mathbf U,Z)$ over $k$ with at most $s$ terms and individual
degrees at most $d$ such that
\begin{equation}\label{eq:simple}
   \widehat h\mid S,\qquad
   \partial_Z S(\boldsymbol{\alpha}_{-i},\beta^{q_h})\ne0
                     \quad\text{for every root $\beta$ of $u$}.
\end{equation}
\end{definition}

\subsection{Root lifting and circuit reconstruction}\label{sec:lifting}
The equations in Definition~\ref{def:data} determine the power series
expansions of the roots at the separating center. A coefficient formula
for these series permits their simultaneous computation by circuits of
constant depth. We assume that $k$ contains $W$ specified distinct
elements, where
\begin{equation}\label{eq:points}
                         W=(2+n+d)^8.
\end{equation}
Over $\Q$ take $0,\ldots,W-1$. We will use $4(nd+1)\Le(2+n+d)^2$.

These points let us extract coefficients at constant depth. Let $P$ have
degree at most $b<W$ in an auxiliary variable, with coefficients in a
polynomial ring over $k$. Any $k$-linear combination of these
coefficients is a linear combination of $b+1$ evaluations of $P$
at distinct points. Compute the weights by inverting
the scalar Vandermonde matrix. A circuit of size $a$ gives one of size
$O((a+1)(b+1))$ with at most two additional layers. This includes
evaluation at one after truncation.

The following coefficient identity is a form of the diagonal formula
of \citet[Prop.~2]{Fur67}. For its use in bounded-depth
factorization see \citet[Theorems~3.1 and~4.3]{BKRSST26} and
\citet[Section~2.6]{BKRS26}. The proof allows nilpotent coefficients.

\begin{lemma}\label{lem:lift-formula}
Let $A$ be a commutative algebra over a field and $P\in A[T,z]$ with
$P(0,0)=0$ and $c=\partial_zP(0,0)\in A^\times$. The unique root
$\delta\in TA[[T]]$ of $P(T,\delta)=0$ satisfies, for $D\Ge1$,
\begin{equation}\label{eq:lift-formula}
 \delta\equiv\sum_{j=1}^{2D}c^{-j-1}[z^{j-1}]
             \bigl((\partial_zP)(cz-P)^j\bigr)\pmod{T^{D+1}}.
\end{equation}
\end{lemma}
\begin{proof}
At order $a\Ge1$ the equation is linear in $[T^a]\delta$ with
coefficient $c$, and all other terms use lower orders. This gives
existence and uniqueness. Divide by the monic polynomial $z-\delta$
to get $P=(z-\delta)V$ with $V(0,0)=c$. In $A((z))[[T]]$ we have
\begin{equation*}
   \frac{z\partial_zP}{P}
       =\sum_{a\Ge0}\delta^az^{-a}+\frac{z\partial_zV}{V}.
\end{equation*}
The last term has no negative powers of $z$, so the coefficient of
$z^{-1}$ on the left is $\delta$.

Expand the same rational function as
\begin{equation*}
   \frac{\partial_zP}{c}\sum_{j\Ge0}
                 \biggl(\frac{cz-P}{cz}\biggr)^j.
\end{equation*}
Give $T$ weight two and $z$ weight one. Since $cz-P$ belongs to
$(T,z^2)$, each monomial of the ratio has weight at least one.
The sum is coefficientwise finite, with $z$-exponents bounded below
at each $T$-order. Multiplication by one minus the ratio verifies the
expansion. The weight of $T^az^{-1}$ is $2a-1$, so for $a\Le D$ we may
omit every $j>2D$. The term $j=0$ contributes nothing. Taking the
coefficient of $z^{-1}$ gives \eqref{eq:lift-formula}.
\end{proof}

For a label $(i,u)$ from $h$, put $q=q_h$ on this axis. Let $u_*(V)$
be the monic polynomial with roots $\beta^q$ as $\beta$ runs through
the roots of $u$. In characteristic zero $u_*=u$. In characteristic
$p$ raise the coefficients of $u$ to the $q$-th power while keeping
the exponents fixed. Frobenius is an automorphism of $k$ and $u_*$
is separable of the same degree as $u$.

\begin{lemma}\label{lem:simultaneous}
Let $S$ satisfy \eqref{eq:simple}, let $D=nd$ and take a vector
$\mathbf B=(B_j)_{j\ne i}$ with $B_j$ equal to zero or $X_j-\alpha_j$.
One can construct a division-free circuit over $k$ computing a polynomial
$R(T,V)\in k[\mathbf X,T,V]$ such that for each root $\gamma$ of $u_*$,
\begin{equation*}
  R(0,\gamma)=\gamma,\qquad
  S(\boldsymbol{\alpha}_{-i}+T\mathbf B,R(T,\gamma))\equiv0\pmod{T^{D+1}}.
\end{equation*}
The circuit has constant depth and polynomial size and formal degree
in $n,s,d$. Its construction uses $\poly(n,s,d)$ field operations.
\end{lemma}
\begin{proof}
The same formula handles all the roots by using $V$ as a parameter.
Set $P=S(\boldsymbol{\alpha}_{-i}+T\mathbf B,V+z)$ and $c(V)=\partial_ZS(\boldsymbol{\alpha}_{-i},V)$.
Compute the inverse $b(V)$ of $c(V)$ modulo $u_*$ by a linear solve,
taking $\deg b<\deg u_*$. This is possible by \eqref{eq:simple}.
Use the polynomial
\begin{equation*}
 R(T,V)=V+\sum_{j=1}^{2D} b(V)^{j+1}[z^{j-1}]
                 \bigl((\partial_zP)(c(V)z-P)^j\bigr).
\end{equation*}
At $V=\gamma$, Lemma~\ref{lem:lift-formula} applied to the root
increment gives the congruence.

Construct $P$ and its derivative from the terms of $S$, differentiating
before substitution. Powers use single product gates. The $z$-degree
before coefficient extraction is at most $(2D+1)d$. Interpolate in
parallel for all the summands. Counting degrees in the formula gives
\begin{equation}\label{eq:lift-degrees}
       \deg_V R\Le(4D+3)d+1,\qquad \deg_T R\Le(2D+1)nd.
\end{equation}
The circuit has constant depth and polynomial fan-in. Its constants
can all be computed in $\poly(n,s,d)$ field operations.
\end{proof}

The product over the roots of $u_*$ is a norm over $k$. To compute
this norm in constant depth, we deform $u_*$ to a polynomial with
distinct roots in $k$.

\begin{lemma}\label{lem:product}
Let $u_*(V)\in k[V]$ be monic separable of degree $1\Le m\Le d$.
Let $b$ be a positive integer with $m^2b^2<W$. Suppose $J(V)$ has
$V$-degree at most $b$ and is given by a division-free circuit over
$k$, possibly with other indeterminates.
Then $\prod_{\gamma:\,u_*(\gamma)=0}J(\gamma)$ has a division-free
circuit over $k$ with an absolute constant increase in depth and a
polynomial increase in size and formal degree in terms of the original
bounds, $n$ and $d$. The extra scalar computations take $\poly(n,d)$
field operations.
\end{lemma}
\begin{proof}
Choose distinct $c_1,\ldots,c_m\in k$ and put
\begin{equation*}
     u_\xi(V)=(1-\xi)\prod_{\nu=1}^m(V-c_\nu)+\xi u_*(V).
\end{equation*}
Let $C_\xi$ be the $m\times m$ matrix of multiplication by $V$ modulo $u_\xi$ in
the power basis. Its entries are affine in $\xi$. Thus
$\det J(C_\xi)$ has $\xi$-degree at most $L=mb$. At $\xi=1$,
evaluation at the roots of $u_*$ diagonalizes multiplication by $V$
over a splitting field. Hence $\det J(C_1)=\prod_\gamma J(\gamma)$.

At $\xi=0$ each $c_\nu$ lifts uniquely to a root $v_\nu(\xi)$ of
$u_\xi$ in $k[[\xi]]$. The differences of the lifted roots are units,
so evaluation at them has an invertible Vandermonde matrix over the
series ring. The same diagonalization gives
\begin{equation*}
                  \det J(C_\xi)=\prod_{\nu=1}^mJ(v_\nu(\xi)).
\end{equation*}
Compute the $v_\nu$ through order $L$ by \eqref{eq:lift-formula}
applied to $u_\xi(c_\nu+z)$. Substitute the truncations into the
product. The resulting polynomial agrees with the determinant through
order $L$ and has $\xi$-degree at most $mbL<W$. Truncate through order
$L$ and evaluate at one by interpolation. The bound on the degree of
the determinant makes this exact.

The lifts use scalar arrays of polynomial degrees in two variables.
Each truncated lift is a sum of scalar multiples of powers of $\xi$.
The substitutions, the parallel product and one interpolation give the
claimed circuit bounds.
\end{proof}

The conjugate products determine the monic part of a factor in any
one variable. Its leading coefficient may itself be a polynomial in all
the other variables. We eliminate it by taking two values with these
other variables fixed.

\begin{lemma}\label{lem:reconstruction}
Given the reconstruction data of Definition~\ref{def:data} and the
points in \eqref{eq:points}, one can construct the normalized factors
in $\poly(n,s,d)$ field operations,
\begin{equation}\label{eq:reconstruction}
            h^\circ(\mathbf X)=\frac{h(\mathbf X)}{h(\boldsymbol{\alpha})},\qquad
            F=F(\boldsymbol{\alpha})\prod_h (h^\circ)^{e_h}.
\end{equation}
Each $h^\circ$ is represented by a division-free circuit over $k$
of absolute constant depth. Its size and formal degree are
polynomial in $n,s,d$.
\end{lemma}
\begin{proof}
Starting at $\boldsymbol{\alpha}$, we move one coordinate at a
time toward $\mathbf X$. The parameter $T$ records the total degree
in the increments $X_i-\alpha_i$. Put $D=nd$, $Y_i(T)=\alpha_i+T(X_i-\alpha_i)$ and
\begin{equation*}
 \mathbf x^{(i)}(T)=(Y_1(T),\ldots,Y_i(T),\alpha_{i+1},\ldots,\alpha_N),
 \qquad \mathbf x^{(0)}(T)=\boldsymbol{\alpha}.
\end{equation*}
Fix a block corresponding to $h$. If the block has no label on
axis $i$, then $h$ is independent of $X_i$ by degree preservation.
Otherwise, let $\mathbf U(T)$ be the common tuple obtained by omitting
coordinate $i$ from $\mathbf x^{(i)}(T)$ and $\mathbf x^{(i-1)}(T)$.

Write $q=q_h$ on this axis. For each root $\beta$ of a label of the
block there, $\gamma=\beta^q$ is a simple root of
$\widehat h(\boldsymbol{\alpha}_{-i},Z)$. Its continuation $\eta_\gamma(T)$ as a root
of $\widehat h(\mathbf U(T),Z)$ is also a root of $S(\mathbf U(T),Z)$. By uniqueness for
the latter equation, Lemma~\ref{lem:simultaneous} computes it modulo
$T^{D+1}$. Use $B_j=X_j-\alpha_j$ for $j<i$ and $B_j=0$ for $j>i$.

The $\gamma$ are precisely the distinct roots of $\widehat h(\boldsymbol{\alpha}_{-i},Z)$.
Their lifts have pairwise invertible differences, so successive
division by $Z-\eta_\gamma(T)$ factors $\widehat h(\mathbf U(T),Z)$ over the series
ring after adjoining the initial roots. Cancelling the invertible
leading coefficient yields
\begin{equation}\label{eq:quotients}
 \frac{h(\mathbf x^{(i)}(T))}{h(\mathbf x^{(i-1)}(T))}
       =\prod_{\gamma}
           \frac{Y_i(T)^q-\eta_\gamma(T)}
                {\alpha_i^q-\eta_\gamma(T)}.
\end{equation}
All denominators are units since $F(\boldsymbol{\alpha})\ne0$. The empty product
gives the same formula on axes absent from the block. For each label
use Lemma~\ref{lem:product} on $Y_i(T)^q-R(T,V)$ and on
$\alpha_i^q-R(T,V)$. By \eqref{eq:lift-degrees} we may take
$b=(4nd+3)d+1$, so $mb\Le4(nd+1)d^2<\sqrt W$. This gives the
two products separately to the required precision over $k$.

Multiply the numerators over all labels of the block to get $A(T)$
and the denominators to get $C(T)$. Put $c=C(0)\in k^\times$. Telescoping
\eqref{eq:quotients} gives
\begin{equation*}
 \frac{A(T)}{C(T)}
        \equiv\frac{h(\boldsymbol{\alpha}+T(\mathbf X-\boldsymbol{\alpha}))}{h(\boldsymbol{\alpha})}
                                                   \pmod{T^{D+1}}.
\end{equation*}
Since $1-C(T)/c$ is divisible by $T$, we have
\begin{equation*}
   \frac{A(T)}{C(T)}\equiv
   \frac{A(T)}c \sum_{a=0}^D\bigl(1-C(T)/c\bigr)^a\pmod{T^{D+1}}.
\end{equation*}
The normalized factor on the right of the first congruence
has $T$-degree at most $D$. We therefore truncate the entire
polynomial on the right of the second congruence through degree $D$
before evaluating at $T=1$. This gives $h^\circ$. Only the scalar $c$ is inverted in this step.

There are at most $nd$ initial roots across the axes. By
\eqref{eq:lift-degrees} the last polynomial before truncation has
$T$-degree at most
\begin{equation*}
             (D+1)D\bigl((2D+1)D+d\bigr)\Le2D^2(D+1)^2<W.
\end{equation*}
One interpolation suffices. The substitutions for the different axes
are independent of the values of the earlier ratios. Hence they add
only constant depth in total. A circuit of depth $a$ and maximum
fan-in $b$ has formal degree at most $b^a$. Here the depth is constant
and both the fan-in and the number of gates are polynomial.
Evaluation of $F$ at $\boldsymbol{\alpha}$ supplies the scalar in
\eqref{eq:reconstruction}.
\end{proof}

\section{Factorization over the rationals}\label{sec:rationals}
By Lemma~\ref{lem:reconstruction}, the principal problem over
$\Q$ is to determine which univariate factors on the coordinate lines
arise from a common irreducible factor of $F$. We determine this
partition by linear equations on restrictions of $F$ to at most
$4(d+1)+2$ variables. A restriction may split an irreducible factor.
The proof of Lemma~\ref{lem:irreducible} establishes that the
equivalence relation generated by all the resulting partitions is exact.

The algebraic argument applies in characteristic zero and in
characteristic $p>d$. In both cases $q_h=1$ on every axis on which
$h$ depends. We assume that $k$ contains the points in
\eqref{eq:points}. Through Lemma~\ref{lem:irreducible} we take
$N\Ge2$, since the case $N=1$ requires only univariate factorization.

\subsection{Coordinate sections}
The equations for the roots in $X_i$ depend on the coefficients of
$F$ in $X_i$. Implicit differentiation with respect to $X_j$ also
requires the $X_j$-derivatives of these coefficients. We select the
free variables of a section using the Jacobian of both families.
Write
\begin{equation}\label{eq:coefficients}
 F=\sum_{a=0}^{d_i}P_{i,a}(\mathbf X_{-i})X_i^a,\qquad
 t=\max_i|\{a:P_{i,a}\ne0\}|.
\end{equation}
For $i<j$ let $\mathcal L_{ij}$ be the list
\begin{equation}\label{eq:list}
  (P_{i,a},\partial_jP_{i,a})_{0\Le a\Le d_i},\qquad
  (P_{j,b},\partial_iP_{j,b})_{0\Le b\Le d_j},
\end{equation}
with zero entries omitted. The Jacobian has one row per entry of
$\mathcal L_{ij}$ and one column for each variable other than
$X_i,X_j$. Choose a nonzero minor of maximum order over $k(\mathbf X)$
and let $\Delta_{ij}$ be its determinant. The empty determinant is
one. Let $I_{ij}$ index the selected columns and $J_{ij}$ the other
columns. Put $r=\max_{i<j}|I_{ij}|$.

For $\boldsymbol{\alpha}\in k^N$, the \emph{coordinate section}
$Q_{ij}$ is obtained from $F$ by setting $X_b=\alpha_b$ for
$b\in J_{ij}$. Its free variables are indexed by
$\{i,j\}\cup I_{ij}$. The two distinguished axes are $i$ and $j$.

\begin{lemma}\label{lem:rank}
The chosen sections have at most $r+2$ variables, where
\begin{equation}\label{eq:rank}
                  r\Le\min\{4t,s,N-2\},\qquad t\Le d+1.
\end{equation}
The minors can be selected in $(s+1)^{O(r+1)}\poly(n,d)$ operations
on field elements and exponent vectors. Each $\Delta_{ij}$ has
individual degrees at most $rd$.
\end{lemma}
\begin{proof}
There are at most $4t$ rows. Multiply each column by the corresponding
variable over $k(\mathbf X)$. A scaled derivative of a monomial multiplies it
by the exponent in that column. Taking coefficients in $X_i$ or $X_j$
and differentiating in the other variable leaves the exponents on the
remaining variables unchanged. Thus every scaled row lies in the span
of the restrictions of the $s$ exponent vectors in $E(F)$. This also holds
after reduction of the exponents in characteristic $p$.

Starting with the empty minor, test all enlargements by one row and
one column. After placing the chosen rows and columns first, each
enlarged determinant equals the current determinant times the
corresponding entry of the Schur complement. If all are zero the
current order equals the rank. We test only polynomially many
determinants, each of order at most $r+1$.

For a determinant of order $b$, compute minors on the first $a$
rows and all sets of $a$ columns, for $0\Le a\Le b$. Expansion in
the last row gives at most $2^b$ minors in all. In a minor of
order $a$ choose one term from each row function before the column
derivatives. For a given choice every nonzero permutation product has
the same exponent vector, since each selected column subtracts its
coordinate vector once. Hence the support size is at most $s^a$.
The individual degrees are at most $ad$. Sparse addition and
multiplication prove the cost bound.
\end{proof}

The sections $Q_{ij}$ all depend on the same point $\boldsymbol{\alpha}$. We
choose it so that passage from each section to either distinguished
line preserves the number of distinct geometric roots.

\Needspace{12\baselineskip}
\begin{lemma}\label{lem:point}
There exists a point $\boldsymbol{\alpha}$ satisfying
\begin{equation}\label{eq:permanent}
 F(\boldsymbol{\alpha})\ne0,\qquad P_{i,d_i}(\boldsymbol{\alpha}_{-i})\ne0\quad(1\Le i\Le N),
 \qquad \Delta_{ij}(\boldsymbol{\alpha})\ne0\quad(i<j).
\end{equation}
The same point can be chosen so that for each $i<j$ and $\ell\in\{i,j\}$ the number of distinct
geometric roots of $Q_{ij}$ in $X_\ell$ equals that of $F_\ell$.
For $Q_{ij}$ we take roots over an algebraic closure of the rational
function field in the other free variables of the section. The sections and
$\boldsymbol{\alpha}$ can be computed without univariate factorization. The
deterministic operation count on field elements and exponent vectors is
\begin{equation*}
                       (2+sd)^{O(r+1)}\poly(n).
\end{equation*}
Over $\Q$ the trial coordinates can be integers of $O((1+nd)\log W)$ bits.
\end{lemma}
\begin{proof}
Assign the coordinates one at a time, keeping each polynomial in
\eqref{eq:permanent} nonzero in the unassigned variables. Over the
field of the other variables a nonzero polynomial excludes at most its
degree in the next coordinate. The sum of these degrees is at most
$(1+N+N^2)(r+1)d<W$. We test each trial by combining like terms in the
sparse tables. This gives a starting point.

Let $\nu_\ell$ be the number of distinct geometric roots of $F_\ell$
at the current point. For any polynomial $G$ of degree $d_\ell$ in
$X_\ell$, all root multiplicities are invertible in $k$. Consequently
the number of distinct roots is $d_\ell-\deg\gcd(G,\partial_\ell G)$.
It is the rank of the following Sylvester map minus $(d_\ell-1)$.
\begin{equation*}
 (A,B)\longmapsto AG+B\partial_\ell G,\qquad
 \deg A<d_\ell-1,\qquad\deg B<d_\ell.
\end{equation*}
Indeed the map into polynomials of degree below $2d_\ell-1$ is square.
After division by the gcd, every relation is a multiple of the relation
between the two coprime quotients in reverse order with opposite signs.
The multiplier has degree less than the gcd degree, giving the nullity.

On $Q_{ij}$ the generic count for $\ell\in\{i,j\}$ is at least
$\nu_\ell$ by Lemma~\ref{lem:specialization}. The product of the leading
coefficient and a nonzero maximal Sylvester minor has individual degrees
at most $2d_\ell d$ in the other free variables. Successive univariate
interpolation shows that it is nonzero somewhere on a grid with
$2d^2+1$ values per variable. Thus the largest rank on the grid among
specializations retaining full degree is the generic rank. No
specialization increases rank. The search takes at most
$(2d^2+1)^{1+r}$ trials per distinguished axis.

Suppose a trial gives a larger count on axis $\ell$. Let $\mathbf y$ be
the witnessing point on the section, taking $y_\ell=\alpha_\ell$.
On the line $\boldsymbol{\alpha}+v(\mathbf y-\boldsymbol{\alpha})$ we require
\eqref{eq:permanent}, all the old counts as lower bounds and the
improved count on $\ell$. For each old count a witnessing minor is
nonzero at $v=0$. A minor witnessing the improvement is nonzero at
$v=1$. Each polynomial in \eqref{eq:permanent} is nonzero at zero.
The sum of their degrees in $v$, including the witnessing minors,
is at most
\begin{equation*}
             (1+N+N^2)N(r+1)d+(N+1)2Nd^2<W.
\end{equation*}
Thus one of the $W$ trial values satisfies every condition. The
algorithm computes the ranks by elimination over $k$ at the trial
points, without expanding the minors as polynomials in $v$.

After each move scan the sections again at the new point. The integer
$\sum_\ell\nu_\ell$ strictly increases and is at most $Nd$. The
number of scans and the number of trials on each line are therefore
polynomial in $n,d$. Together with Lemma~\ref{lem:rank} and the grid
size this gives the asserted cost. Over $\Q$, the initial coordinates,
new grid entries and parameters $v$ have absolute value at most $W$.
Each move increases the maximum of $W$ and all coordinate
magnitudes by a factor of at most $2W+1$. The bound of $Nd$ moves
therefore gives $O((1+nd)\log W)$ bits per coordinate.
\end{proof}

\subsection{Recombination equations}
A single irreducible factor of $Q_{ij}$ can give rise to several
labels on either line. We characterize the linear combinations of
logarithmic derivatives for which multiplication by $Q_{ij}$ yields
a polynomial of individual degree at most $d$.
For a lifted factor $g$ of the input $f$, \citet[p.~22]{BHKS09}
test high-degree coefficients of $fg'/g$ in recombination.
\citet{Lec10} uses residues and resultants in the bivariate case.
We truncate in each free variable and allow repeated factors.

Factor the $N$ polynomials $F_i$ at the point of Lemma~\ref{lem:point}.
Fix $i<j$ and write $Q=Q_{ij}$. For $b\in\{i,j\}\cup I_{ij}$ set
$z_b=X_b-\alpha_b$. Fix one of the two axes $\ell\in\{i,j\}$.
For a root $\beta$ of a label $(\ell,u)$ of weight $m$, we seek
a power series $\widetilde\rho_{\ell,\beta}$ over $k(\beta)$ in
the $|I_{ij}|+1$ free increments other than $z_\ell$. Its defining
equations are
\begin{equation}\label{eq:sectionroot}
       (D_\ell^{[m-1]}Q)|_{X_\ell=\widetilde\rho_{\ell,\beta}}=0,\qquad
       \widetilde\rho_{\ell,\beta}(0)=\beta.
\end{equation}
At the initial root, $\partial_\ell D_\ell^{[m-1]}Q=mD_\ell^{[m]}Q$
is nonzero since $\beta$ has weight $m$ and $m$ is invertible.
Solving by total degree gives a unique series over $k(\beta)$.

By Lemmas~\ref{lem:specialization} and~\ref{lem:point}, $\beta$ is a
simple root of the restriction of exactly one irreducible factor $h$
of $Q$ over $k$, and $h$ has exponent $m$ in $Q$. The product rule
\eqref{eq:hasse} gives $h\mid D_\ell^{[m-1]}Q$, so the lift of
$\beta$ as a root of $h$ satisfies \eqref{eq:sectionroot}. The
leading coefficient and all differences of distinct lifts are units.
The lifts thus give all roots of $Q$ in $X_\ell$ with their weights.

Assign a variable $\lambda_{\ell,u}\in k$ to each label on the axis and
form
\begin{equation}\label{eq:lognumerator}
 A_\ell=Q\sum_u\lambda_{\ell,u}
                  \sum_{\beta:\,u(\beta)=0}\frac{1}{X_\ell-\widetilde\rho_{\ell,\beta}}.
\end{equation}
After cancellation this is a polynomial of degree below $d_\ell$ in
$X_\ell$. Its coefficients are series over $k$ since summation over
the roots of each $u$ is the trace from $k[V]/(u)$. Put
\begin{equation}\label{eq:box}
          \Lambda=2d^2+1,\qquad
          \mathfrak b_\ell=(z_b^\Lambda:b\in\{i,j\}\cup I_{ij},\ b\ne\ell).
\end{equation}
Let $A_\ell^0$ be the unique representative modulo $\mathfrak b_\ell$
with every indicated exponent less than $\Lambda$.

\begin{lemma}\label{lem:degree}
Require the coefficients in $A_\ell^0$ with any increment exponent
greater than $d$ to vanish. These linear equations hold exactly when
the $\lambda_{\ell,u}$ are constant on the labels of each irreducible
factor of $Q$ on this axis. For a solution, with $\lambda_{\ell,h}$
the common value for $h$, one has
\begin{equation}\label{eq:logarithmic}
      \frac{A_\ell^0}{Q}
          =\sum_{h:\,\deg_{X_\ell} h>0}\lambda_{\ell,h}
                                       \frac{\partial_\ell h}{h}.
\end{equation}
\end{lemma}
\begin{proof}
For values constant on each factor, the sum over its distinct lifted
roots gives its logarithmic derivative in $X_\ell$. Multiplication by
$Q$ gives a polynomial of individual degrees at most $d$, unchanged
by the truncation. This proves sufficiency and the formula.

Conversely, assume the degree equations. Fix a factor $h$ of exponent
$m$ and a root of one of its labels with lift $\rho$ and assigned
value $\lambda$. Put
\begin{equation*}
           B=D_\ell^{[m-1]}A_\ell^0-\lambda D_\ell^{[m]}Q.
\end{equation*}
At $X_\ell=\rho$ this vanishes modulo $\mathfrak b_\ell$. In
\eqref{eq:lognumerator} the summand for $\rho$ removes one of the $m$
copies of $X_\ell-\rho$, and every other summand retains all $m$.
Differentiation in $X_\ell$ and substitution at $\rho$ preserve
congruences in the other increments.

If $B\ne0$, take $\Res_{X_\ell}(h,B)$. The adjugate of the Sylvester
matrix expresses the resultant as a polynomial combination of $h$ and
$B$. Substituting $\rho$ puts it in $\mathfrak b_\ell$ over the series
ring containing $\rho$. On the other hand, in every other variable its
degree is at most
\begin{equation*}
               (\deg_{X_\ell} h)d+(\deg_{X_\ell} B)d\Le2d^2<\Lambda.
\end{equation*}
Translation preserves the bound. The resultant therefore vanishes as
a polynomial. By irreducibility over the fraction field and primitivity
we get $h\mid B$, which also holds if $B=0$.

At a root of any other label $(\ell,u')$ of $h$ on the same line, set
all other increments to zero. The same coefficient calculation now
gives $0=(\lambda_{\ell,u'}-\lambda)D_\ell^{[m]}Q$ at the root.
Its weight is $m$, so the last factor is nonzero. Hence the values
agree as required.
\end{proof}

The degree tests leave independent choices of value on the two axes
even for a factor involving both variables. Equality of mixed partial
derivatives relates these choices. This is the closedness condition
used in bivariate factorization by \citet{Gao03}.

\begin{lemma}\label{lem:recombination}
Impose the two degree tests of Lemma~\ref{lem:degree} and the identity
\begin{equation}\label{eq:mixed}
      Q\partial_j A_i^0-A_i^0\partial_j Q
             =Q\partial_i A_j^0-A_j^0\partial_i Q.
\end{equation}
The solutions are exactly the assignments constant on all labels from
each irreducible factor of $Q$ on the two axes together. Given the
univariate factorizations, the resulting partition can be computed
in $(d+1)^{O(r+1)}\poly(n,s)$ field operations.
\end{lemma}
\begin{proof}
Divide \eqref{eq:mixed} by $Q^2$ and use \eqref{eq:logarithmic}.
A factor involving only one of $X_i,X_j$ gives zero in the difference.
A factor involving both contributes
\begin{equation*}
     (\lambda_{i,h}-\lambda_{j,h})
       \frac{h\partial_i\partial_jh-\partial_i h\,\partial_j h}{h^2}.
\end{equation*}
Multiply by $h^2$ and reduce modulo $h$ in the localization at $(h)$.
The other contributions vanish. Both $\partial_i h$ and $\partial_j h$
are nonzero since the characteristic is zero or greater than $d$.
Neither is divisible by $h$, by degree in the differentiated variable.
Hence $\lambda_{i,h}=\lambda_{j,h}$. Conversely, agreement makes each
contribution zero. Every indicator of a class of labels is a solution.
Thus two labels belong together exactly when they have equal entries
on every vector of a basis of the solution space.

For the computation put $a=|I_{ij}|+1$ and $D_0=a(\Lambda-1)$. Work over
$k[V]/(u)$ with $\beta$ the class of $V$. In \eqref{eq:sectionroot}
replace each increment $z_b$ by $Tz_b$ and substitute $V+z$ for
$X_\ell$. At $T=z=0$ the equation vanishes and its $z$-derivative
is a unit. Apply \eqref{eq:lift-formula} modulo $\mathfrak b_\ell$
through order $D_0$ and add the initial root. The coefficient of
$T^j$ is homogeneous of degree $j$ in the increments, since the
substitution scales the unique lift. Terms of degree above $D_0$
vanish modulo $\mathfrak b_\ell$. Setting $T=1$ therefore gives
$\widetilde\rho_{\ell,\beta}$ to the required precision.

Compute products by convolution on arrays with $\Lambda^a$ positions in
the increments and polynomial degrees in $T,z,V$. Divide $Q$
synthetically by $X_\ell-\widetilde\rho_{\ell,\beta}$ and take
coefficientwise traces to obtain the column of \eqref{eq:lognumerator}
for this label. Compute each trace by summing the diagonal entries
of the multiplication matrix in the power basis.

After taking traces the array for each label has at most
$(d+1)(2d^2+1)^{1+r}$ positions over $k$. Before taking traces each
position needs at most $\deg u\Le d$ field elements. For
\eqref{eq:mixed} use the parts of individual degrees
at most $d$, since the other coefficients are already required to
vanish. The products in \eqref{eq:mixed} have individual degrees at most $2d$.
Coefficient comparison and elimination with at most $2d$ unknowns cost
a polynomial in the array size, $n$ and $s$.
\end{proof}

\subsection{Irreducibility of the component products}
The partitions of Lemma~\ref{lem:recombination} define a graph
on the labels of the $N$ lines. Two distinct labels are adjacent if
they lie in a common class on some $Q_{ij}$, even if they belong to
the same axis. The two endpoints have equal weight, namely the
multiplicity of the corresponding factor of $Q_{ij}$. For a connected
component $C$ denote this common weight by $m_C$. Let $C_i$ be the
set of roots of its labels on axis $i$ and $a_{C,i}=|C_i|$.

Lemma~\ref{lem:point} guarantees preservation of root counts on the
sections. At this stage the corresponding assertion for $F$ over
$k(\mathbf X_{-i})$ is still to be proved. We therefore define the global
series using the derivative equations, which have simple roots on
the lines.

For $\beta\in C_i$ define $\rho_{i,\beta}$ in all increments
$z_b=X_b-\alpha_b$ with $b\ne i$ by
\begin{equation}\label{eq:fullroot}
      (D_i^{[m_C-1]}F)|_{X_i=\rho_{i,\beta}}=0,\qquad
      \rho_{i,\beta}(0)=\beta.
\end{equation}
The initial derivative is nonzero for the same reason as in
\eqref{eq:sectionroot}. By uniqueness, $\rho_{i,\beta}$ restricts
to $\widetilde\rho_{i,\beta}$ on each section with distinguished axis $i$.
In $\overline{k}[[z_1,\ldots,z_N]]$ set
\begin{equation}\label{eq:ratios}
  R_{C,i}=\prod_{\beta\in C_i}\frac{X_i-\rho_{i,\beta}}{\alpha_i-\rho_{i,\beta}},
  \qquad \omega_{C,i}=\frac{\partial_iR_{C,i}}{R_{C,i}}
                 =\sum_{\beta\in C_i}\frac1{X_i-\rho_{i,\beta}}.
\end{equation}
All denominators are units since $F(\boldsymbol{\alpha})\ne0$. The products and
sums have coefficients in $k$ by conjugacy on each whole label.
For $C_i=\varnothing$ they are one and zero, respectively. Write
$\mathbf X^{[i]}$ for $\mathbf X$ with $X_i$ replaced by $\alpha_i$.

In characteristic $p>d$, ordinary derivatives annihilate $p$-th
powers, but reduction modulo the $z_i^p$ preserves every coefficient
of $F$ and its factors. Put
\begin{equation}\label{eq:ring}
 \mathcal R=
 \begin{cases}
  k[[z_1,\ldots,z_N]] & \text{in characteristic zero},\\
  k[[z_1,\ldots,z_N]]/(z_1^p,\ldots,z_N^p)& \text{in characteristic $p>d$}.
 \end{cases}
\end{equation}
Ordinary partial derivatives descend to the quotient since
$\partial_i z_b^p=0$. Each class has a unique representative of
degree below $p$ in every increment. We now use the Jacobian of
\eqref{eq:list} to extend identities from $Q_{ij}$ to $\mathcal R$.

\begin{lemma}\label{lem:propagation}
For each $c\in J_{ij}$ the list $\mathcal L_{ij}$ in \eqref{eq:list}
is annihilated by a derivation of the form
\begin{equation*}
       \mathcal D_c=\partial_c-\sum_{b\in I_{ij}}\mu_{cb}\partial_b,
\end{equation*}
where the $\mu_{cb}$ are rational functions regular at $\boldsymbol{\alpha}$.
Over any extension of $k$, a series $\Psi$ annihilated by all these
derivations and vanishing at $\mathbf z_{J_{ij}}=0$ represents zero in the
corresponding ring $\mathcal R$.
\end{lemma}
\begin{proof}
Express column $c$ in the basis indexed by $I_{ij}$. Solving on the
pivot rows gives denominator $\Delta_{ij}$, a unit at $\boldsymbol{\alpha}$ by
\eqref{eq:permanent}. The column relation gives $\mathcal D_c P=0$
for every $P\in\mathcal L_{ij}$.

Consider the total degree in the omitted increments $z_c$,
$c\in J_{ij}$, with coefficients in the other increments. Work
directly in $\mathcal R$, extending the constants if necessary.
In positive characteristic use the unique representative with
all exponents below $p$. If the image of $\Psi$ were nonzero, its
lowest homogeneous part in the omitted increments would have
positive degree, since $\Psi$ vanishes when they are set to zero.

For $b\in I_{ij}$, differentiation by $\partial_b$ does not lower
this degree, and neither does multiplication by the regular series
$\mu_{cb}$. Thus $\mathcal D_c\Psi=0$ forces $\partial_c$ to
annihilate the lowest homogeneous part for every $c\in J_{ij}$.
This is impossible. Each monomial of positive degree involves some
$z_c$ with a positive exponent that is nonzero in the field, and
distinct monomials differentiated in $z_c$ cannot cancel.
\end{proof}

\begin{lemma}\label{lem:identities}
For each component $C$ and each pair $i\ne j$ the following identities
hold in $\mathcal R$,
\begin{equation}\label{eq:identities}
     \partial_j\omega_{C,i}=\partial_i\omega_{C,j},\qquad
     \prod_{C'}R_{C',i}^{m_{C'}}=\frac{F(\mathbf X)}{F(\mathbf X^{[i]})}.
\end{equation}
The product runs over all connected components.
\end{lemma}
\begin{proof}
On the section of the pair, the indicator of $C$ is constant on every
class in Lemma~\ref{lem:recombination}. Its two sums in
\eqref{eq:ratios} restrict to the logarithmic derivatives given by
\eqref{eq:logarithmic}. Dividing \eqref{eq:mixed} by the square of
the section gives the first identity there. For the second identity
on the section, the local lifts account for all roots with their
weights. Divide the factorization of the section in $X_i$ by
its value at $X_i=\alpha_i$ to cancel the leading coefficient.

We check the hypotheses of Lemma~\ref{lem:propagation} in the full
series ring. The derivation $\mathcal D_c$ fixes $X_i,X_j$ and kills
the coefficients of $F$ in each of these two variables. For a root
$\beta\in C_i$ put \mbox{$P(Y)=(D_i^{[m_C-1]}F)|_{X_i=Y}$}.
The derivation kills the coefficients of $P$. Applying $\mathcal D_c$
to $P(\rho_{i,\beta})=0$ gives $\mathcal D_c\rho_{i,\beta}=0$ since
$(\partial_Y P)(\rho_{i,\beta})$ is a unit.

The derivatives of the coefficients with respect to $X_j$ were
included in \eqref{eq:list}. Hence $\mathcal D_c$ kills the
coefficients of $\partial_j P$ as well. Implicit differentiation gives
\begin{equation*}
       \partial_j\rho_{i,\beta}
          =-\frac{(\partial_j P)(\rho_{i,\beta})}
                  {(\partial_Y P)(\rho_{i,\beta})}.
\end{equation*}
Thus $\mathcal D_c$ kills $\partial_j\rho_{i,\beta}$, and
\eqref{eq:ratios} gives $\mathcal D_c(\partial_j\omega_{C,i})=0$.
Interchanging $i$ and $j$ gives $\mathcal D_c(\partial_i\omega_{C,j})=0$.
Neither step requires the derivations to commute.
Finally, $F(\mathbf X^{[i]})$ is obtained by evaluating the same
coefficient list at the constant $\alpha_i$. Thus both differences
in \eqref{eq:identities} are killed by all the indicated derivations.
Their vanishing on the section proves the result.
\end{proof}

\begin{lemma}\label{lem:global}
For each component $C$ there is a polynomial $G_C\in k[\mathbf X]$ with
$G_C(\boldsymbol{\alpha})=1$ and $\deg_{X_i} G_C=a_{C,i}$. Its restriction to axis $i$
is the product of its labels on that axis, each once, normalized to be
one at $\alpha_i$. In $k[\mathbf X]$ one has
\begin{equation}\label{eq:global}
              \frac{F(\mathbf X)}{F(\boldsymbol{\alpha})}=\prod_C G_C(\mathbf X)^{m_C}.
\end{equation}
\end{lemma}
\begin{proof}
Start at $\boldsymbol{\alpha}$ and replace its coordinates by
$X_1,\ldots,X_N$ in any order. Each time we replace coordinate $i$,
evaluate $R_{C,i}$ at the resulting tuple. This amounts to setting
the increments of the as yet unchanged coordinates to zero, which
is well defined in $\mathcal R$. Multiply the $N$ resulting units.
To prove independence of the order, exchange two consecutive
coordinates $j,i$. The ratio of the two products is obtained by
setting the later increments to zero in
\begin{equation*}
     B=\frac{R_{C,i}(\mathbf X)R_{C,j}(\mathbf X^{[i]})}
             {R_{C,j}(\mathbf X)R_{C,i}(\mathbf X^{[j]})}.
\end{equation*}
The mixed logarithmic derivative of each specialized factor vanishes.
Since $\partial_j(\partial_i R/R)=\partial_i(\partial_j R/R)$ for
every unit $R$, \eqref{eq:identities} gives
\begin{equation*}
 \partial_j\bigl(\partial_i B/B\bigr)
      =\partial_j\omega_{C,i}-\partial_i\omega_{C,j}=0.
\end{equation*}
In $\mathcal R$ the kernel of $\partial_j$ consists of series
independent of $z_j$, since in positive characteristic the exponents
in \eqref{eq:ring} are below $p$. On $z_j=0$ we have $B=1$, so
$\partial_i B/B$ vanishes there and hence everywhere. Thus $B$ is
independent of $z_i$ and equals one at $z_i=0$. Setting
the later increments to zero now proves invariance under the exchange.

In an order ending with $i$, only the last ratio depends on $X_i$.
Its roots in \eqref{eq:ratios} are series independent of $X_i$, so the
degree in $X_i$ is at most $a_{C,i}$. Taking each coordinate last in
turn proves that the product is represented by an ordinary polynomial
$G_C$ with these individual degree bounds. The restriction of $G_C$
to the $i$-th coordinate line is
\begin{equation*}
                 \prod_{\beta\in C_i}\frac{X_i-\beta}{\alpha_i-\beta}.
\end{equation*}
This proves the normalization and equality in each degree bound, since
$a_{C,i}\Le d$ and $d<p$ in positive characteristic.

Now take the product over the components with their weights along a
fixed order. By the second identity of \eqref{eq:identities}, the
successive quotients telescope to $F(\mathbf X)/F(\boldsymbol{\alpha})$ in $\mathcal R$.
On axis $i$ the initial roots with multiplicities give
$\sum_C m_Ca_{C,i}=d_i$. Hence both sides have individual degrees
bounded by $d_i$ on every axis. In characteristic zero the map to
the full series ring is injective. In characteristic $p>d$ the
difference has degree less than $p$ in every increment, so its
vanishing in the quotient gives the polynomial identity
\eqref{eq:global}.
\end{proof}

A product identity alone would allow a component to contain several
irreducible factors. To exclude that possibility, we use the origin of
each edge in a single irreducible factor on a section.

\begin{lemma}\label{lem:irreducible}
The polynomials $G_C$ are irreducible over $k$ and pairwise
nonassociate. The point of Lemma~\ref{lem:point} is a separating center
for $F$.
\end{lemma}
\begin{proof}
Every component contains a label, so $G_C$ is nonconstant.
Lemma~\ref{lem:global} gives equality of every axis degree with
the degree on the corresponding line. By additivity, each irreducible
divisor of $G_C$ retains its own degrees and therefore has a label.
All the line restrictions of $G_C$ are squarefree. Its irreducible
divisors thus occur once and partition the vertices of $C$ into
nonempty parts.

Take any edge of $C$ from a section $Q_{ij}$ and let $h$ be the
section factor giving the edge. Restrict \eqref{eq:global} to the
section. No restricted factor vanishes because the section contains
$\boldsymbol{\alpha}$. By primality, $h$ divides the restriction of some $G_{C'}$.
Both endpoints must then be labels of $G_{C'}$, so $C'=C$.
Factor $G_C$ over $k$ before restriction. The same primality shows
that $h$ divides the restriction of one of these irreducible factors,
which therefore has both endpoints as labels. No edge crosses the
partition. Connectivity proves irreducibility. Different components
have disjoint nonempty label sets, excluding associates.

On each axis the positive-degree factors have separable, pairwise
coprime restrictions with their full degrees. Since $q_h=1$, the sum
of these degrees is also the number of distinct geometric roots over
the rational function field by Lemma~\ref{lem:specialization}.
This proves separation.
\end{proof}

Each component now specifies an irreducible factor. The root
equations in \eqref{eq:fullroot} supply the sparse multiples needed
for reconstruction.

\begin{lemma}\label{lem:sections}
Suppose $k$ has characteristic zero or greater than $d$ and contains the points in
\eqref{eq:points}. Computing the reconstruction data for $F$
deterministically takes at most $N$ univariate factorizations over $k$
of degree at most $d$. With $r=0$ for $N=1$, the number of further
operations on field elements and exponent vectors is at most
\begin{equation}\label{eq:section-cost}
       (2+sd)^{O(r+1)}\poly(n)\Le s^{O(d)}\poly(n,d).
\end{equation}
\end{lemma}
\begin{proof}
For $N\Ge2$ find the point by Lemma~\ref{lem:point}, factor each line
restriction once and apply Lemma~\ref{lem:recombination} to
each pair. Lemma~\ref{lem:irreducible} gives the partition and
\eqref{eq:global} gives its multiplicities. If $N=1$, choose a nonroot
among the first $d+1$ points in \eqref{eq:points} and factor $F$ directly.

For a label of weight $m$ take $q_h=1$ and
\begin{equation*}
                 S(\mathbf U,Z)=(D_i^{[m-1]}F)|_{X_i=Z}.
\end{equation*}
In every summand of the product rule for the derivative of a multiple
of $h^m$ at least one copy of $h$ is undifferentiated. At the specified
root the derivative of $S$ is the nonzero value of $mD_i^{[m]}F$.
Each input term produces at most one term, proving \eqref{eq:simple}
in the ordinary polynomial ring.

The cost of the searches and linear equations gives the first bound.
For the second, \eqref{eq:rank} gives $r\Le\min\{4(d+1),s\}$
when $N\Ge2$, and $r=0$ when $N=1$. The nonconstant remainder has $s\Ge2$ terms.
If $s\Ge d$, then $\log(2+sd)=O(\log s)$. If $2\Le s<d$, then
\begin{equation*}
       s\log d=s\log s+s\log(d/s)\Le d\log s+d/\ln 2.
\end{equation*}
Both cases give $(r+1)\log(2+sd)=O(d\log s)$. The exponent vectors,
indices and loop counters use polynomially many bits in $n,s,d$.
\end{proof}

\subsection{Bit complexity}
Over $\Q$ the recombination equations and the output circuits require
different height bounds. The dimensions of the linear systems may
grow with $r$ in the exponent. The circuits use only the partition
determined by those systems, so their constants admit bit bounds
polynomial in $n,s,d,H$ with absolute exponents.

\begin{lemma}\label{lem:linear}
Rational ranks, determinants, solutions of linear systems, kernel
bases and interpolation have deterministic bit cost polynomial in
the dimensions and entry bit lengths. The same holds for multiplication
tables, traces and inverses of units in a specified monic univariate
quotient, and for complete dense univariate factorization over $\Q$.
\end{lemma}
\begin{proof}
Clear denominators by their product, whose bit length is at most one
plus the sum of their lengths. An integer minor of order $a$ with
entries bounded in magnitude by $2^b$ has magnitude at most $a!2^{ab}$.
In elimination with row and column pivoting, each Schur complement entry
is a bordered minor divided by the current pivot minor, by the block
determinant formula. Reduced entries thus have polynomial bit length.
Independent rows and columns followed by Cramer's rule give the same
bound for solutions and kernel bases. Interpolation is a Vandermonde
solve.

For a monic modulus of degree $m$, products of two power basis
elements have degree below $2m$. Equating coefficients gives a linear
system for the quotient and remainder. The resulting multiplication
matrices give traces by summing diagonal entries and inverses by
a linear solve.

For univariate factorization clear denominators and take the primitive part. Apply
\citet[Theorem~3.6]{LLL82} and normalize the factors to be monic.
The multiplicities can also be recovered by exact division, testing
divisibility by successive powers of each factor through the input
degree. If an integer factor has leading coefficient $c$ and sum of
absolute coefficients $A$, the corresponding sum for its $j$-th
power is at most $A^j$. Dividing this power by $c^j$ makes it monic.
Since $|c|\Le A$, each coefficient then has bit length $O(j\log(2A))$.
\end{proof}

\begin{lemma}\label{lem:heights}
Let a division-free circuit have $S$ wires and rational inputs of bit
length at most $b$. If the formal degree is at most $\Delta$ at every
gate, with degree one at each input, all reduced gate values have bit
length $O((S+1)(b+1)\Delta)$.
\end{lemma}
\begin{proof}
Fix a gate and retain only its predecessors and the gate itself.
There are at most $S+1$ inputs. Replacing sums and products by binary
trees preserves formal degree and uses at most $S$ binary gates.
Let $Q_0$ be the product of the input denominators. At formal degree
$w$ the denominator divides $Q_0^w$, by induction using the maximum
at sums and addition of degrees at products. At depth $j$ the
magnitude is at most $2^{w(b+j)}$, since a binary sum costs a factor
of at most two and a product adds the two degrees. Use $j\Le S$ and
$Q_0\Le2^{(S+1)b}$. Computing and reducing the fraction at each
binary gate takes polynomial time in the stated bit bound.
\end{proof}

\begin{lemma}\label{lem:rational-cost}
Let $F$ be the nonconstant remainder in \eqref{eq:monomial} over
$\Q$, with coefficient bit bound $H$ as in Theorem~\ref{thm:rational}.
For $N=1$ set $r=0$. The bit cost of computing the reconstruction data
for $F$ and the circuits for its irreducible factors is
\begin{equation*}
               (2+sd)^{O(r+1)}\poly(n,H).
\end{equation*}
The bit lengths of $F(\boldsymbol{\alpha})$
and all circuit constants are polynomial in $n,s,d,H$.
\end{lemma}
\begin{proof}
Multiply $F$ by the product of the positive denominators of its
coefficients. This integer has bit length at most $1+sH$. Retain it
to recover the scalar. For $N=1$, take a nonroot
in $\{0,\ldots,d\}$ and use Lemma~\ref{lem:linear} directly.

Suppose $N\Ge2$. A coefficient in a partial
determinant of order $b\Le r+1$ in Lemma~\ref{lem:rank} is a sum of
at most $b!s^b$ products. Each product has $b$ input coefficients,
each multiplied by an integer of magnitude at most $d^2$ from at most
two differentiations. The bound gives polynomial bit lengths in
$n,s,d,H$, also for partial sums.

The coordinates in Lemma~\ref{lem:point} have $O((1+nd)\log W)$ bits.
Each monomial of a minor has total degree at most $bnd$, so its
evaluation adds polynomially many bits. Summing even $s^{O(r+1)}$
integer terms adds only $O((r+1)\log s)$ bits. At each trial evaluate
the fixed polynomials afresh. The same bounds hold for the sections
and line restrictions. By Lemma~\ref{lem:linear} each rank computation
and each of the $N$ univariate factorizations takes polynomial bit
time, so the label coefficients have polynomial bit length.

For a label $(\ell,u)$ in Lemma~\ref{lem:recombination}, take
$D_0=(|I_{ij}|+1)(\Lambda-1)$ with $\Lambda$ as in \eqref{eq:box}. The inverse of the
initial derivative in
$\Q[V]/(u)$ has a representative of degree below $\deg u$ and
polynomial bit length by Lemma~\ref{lem:linear}. Before reduction modulo $u$,
the lift has $V$-degree at most $(4D_0+3)d+1$, by the same count as
in \eqref{eq:lift-degrees}. Synthetic division uses powers of the
lift of order at most $d$. Thus reduction modulo $u$ and trace are
linear maps on polynomially many powers of $V$, with entries of
polynomial bit length by Lemma~\ref{lem:linear}.

In the circuit computing the rational entries of the system, the formal
degree of a convolution is at most the sum of the two input bounds. The powers
in \eqref{eq:lift-formula} have exponents at most $2D_0+1$. Each term
in \eqref{eq:mixed} introduces one more product with $Q$ or a
derivative of $Q$. Hence this division-free circuit has formal
degree polynomial in $n,s,d$ and
size $(d+1)^{O(r+1)}\poly(n,s)$. Lemma~\ref{lem:heights} bounds all
intermediate bit lengths by a polynomial in this size and $H$.
Solving the systems by Lemma~\ref{lem:linear} preserves the asserted
time bound. Comparing entries of the basis vectors gives the edges.

For all $N$ the circuit construction uses the labels, the center and
the sparse derivatives of $F$. The system solutions supply no
scalar constants. The derivative inverses and interpolation weights
have polynomial bit length by Lemma~\ref{lem:linear}. For the scalar
deformation of Lemma~\ref{lem:product}, the same convolution argument
applies to arrays in just two variables of polynomial degrees.
Lemma~\ref{lem:heights} now applies with polynomial size in $n,s,d$.
Finally the denominator at $T=0$ in the proof of
Lemma~\ref{lem:reconstruction} is evaluated by a circuit of
polynomial size and formal degree and inverted once. To recover $F(\boldsymbol{\alpha})$,
evaluate the integer polynomial at the center and divide by the
original multiplier. Both operations preserve the bit bound.
\end{proof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Proof of Theorem 1}{proof.rational}
\begin{proof}[Proof of Theorem~\ref{thm:rational}]
Remove the variable factors by \eqref{eq:monomial}. A constant
remainder gives the scalar directly. Otherwise use
Lemma~\ref{lem:sections} over $\Q$ and construct
\eqref{eq:reconstruction} by Lemma~\ref{lem:reconstruction}.
Restore the variable factors with their recorded multiplicities.
The scalar is the value of the original remainder at the center.
Lemma~\ref{lem:rational-cost} and \eqref{eq:section-cost}
give the bit bound, including the output. The formal degrees are
polynomial in $n,s,d$ and the rational constants have polynomial
bit length in $n,s,d,H$.
\end{proof}

The rank bound in \eqref{eq:rank} can be small even for large $d$.
For example, if the exponents of each $X_i$ lie in $\{0,1,a_i\}$
for some integer $a_i\Ge2$, then $r\Le12$ regardless of the $a_i$.

\begin{lemma}\label{lem:exponents}
For the input of Theorem~\ref{thm:rational}, let $t$ be the maximum
number of distinct exponents of any one variable among the terms,
counting zero if it occurs. The same output can be computed in
$(2+sd)^{O(t)}\poly(n,H)$ bit operations.
\end{lemma}
\begin{proof}
For nonconstant $F$ this is exactly the $t$ in \eqref{eq:coefficients}.
Removing the monomial translates the exponent vectors, and each
discarded variable has only one exponent. Apply $r\Le4t$ in
Lemma~\ref{lem:rational-cost}. The monomial case is immediate.
\end{proof}

\section{Factorization over prime fields}\label{sec:prime}
In characteristic $p$ an irreducible factor $h$ of positive
$X_i$-degree contributes zero to $\partial_i F/F$ if $p\mid e_h$
or if the power $q_h$ in \eqref{eq:weights} exceeds one. The fraction
$D_i^{[q_h]}h/h$ has a pole of order $q_h$ at every geometric
$X_i$-root of $h$, since its numerator is the derivative of the
separable polynomial $\widehat h$ evaluated at $X_i^{q_h}$.

Let $k$ be a finite extension of $\F_p$ of degree $a$, given by a
basis and a multiplication table. Arithmetic in $k$ takes
$\poly(a,\log p)$ bit operations per field operation, including
inversion by linear algebra. Until descent, irreducibility of a
multivariate factor is over $k$. Assume that the remainder $F$ in
\eqref{eq:monomial} is nonconstant, so $s\Ge2$ and $d\Ge1$.
On a fixed axis write $Y=X_i$, $\mathbf U=\mathbf X_{-i}$ and
$m=\deg_Y F$. In arguments on one axis $F$ may also be any partial
specialization in $\mathbf U$ with $m>0$. The bounds $s,d$ always refer to
the original input.

\subsection{Residue spaces}\label{sec:residues}
For a power $q$ of $p$, a simple pole in $Z$ gives a pole of order
$q$ under $Z=Y^q$. The differential equation of
\citet{Nie93,Nie94} for simple poles with residues in $\F_p$ applies
over the possibly imperfect field $k(\mathbf U)$. Its higher-order analogues
bound the support of the numerator in the parameters $\mathbf U$.

For $P\in k[\mathbf U,Z]$ let $E_{\mathbf U}(P)$ consist of
the exponent vectors in $\mathbf U$ with nonzero coefficient
in $k[Z]$. For $F$ use coefficients in $k[Y]$. Initially these vectors have $N-1$ entries. Put
\begin{equation}\label{eq:digits}
 J=\lceil\log_p(d+1)\rceil,\qquad B=p^J,\qquad L=(p-1)J.
\end{equation}
With the ceiling taken coordinatewise, define
\begin{equation}\label{eq:support}
 \mathcal S=\biggl\{\biggl\lceil
  \frac1B\sum_{j=0}^{J-1}p^j\sum_{\ell=1}^{p-1}\mathbf v_{j\ell}
  \biggr\rceil:\mathbf v_{j\ell}\in E_{\mathbf U}(F)\biggr\}.
\end{equation}
There are at most $s^L$ choices. Since the weights sum to $B-1$,
each coordinate is at most $d$. For $N=1$ we use the empty vector.

\begin{lemma}\label{lem:poles}
Let $P,A\in k[\mathbf U,Z]$ with $P\ne0$ and $\deg_Z A<\deg_Z P$. Then
\begin{equation}\label{eq:poles}
                 D_Z^{[p-1]}(AP^{p-1})=A^p
                 \quad\Longleftrightarrow\quad
                 \frac AP=\sum_{\theta}\frac{c_\theta}{Z-\theta},
                 \qquad c_\theta\in\F_p,
\end{equation}
where the $\theta$ are distinct in $\overline{k(\mathbf U)}$ and the sum may
be empty. Under these equivalent conditions, $E_{\mathbf U}(A)\subseteq
\mathcal S$ if $E_{\mathbf U}(P)\subseteq E_{\mathbf U}(F)$ and $A$ has individual
$\mathbf U$-degrees at most $d$.
\end{lemma}
\begin{proof}
For $R=A/P$ and any power $b>1$ of $p$,
\begin{equation*}
 D_Z^{[b-1]}(AP^{b-1})=D_Z^{[b-1]}(RP^b)=P^bD_Z^{[b-1]}R,
\end{equation*}
since $P(\mathbf U,Z+T)^b$ has no term of $T$-degree between $1$ and $b-1$.
For $b=p$ the equation on the left of \eqref{eq:poles} thus gives
$D_Z^{[p-1]}R=R^p$. At a pole of order $t$, the two sides have pole
orders at most $t+p-1$ and exactly $pt$, respectively. Hence $t=1$.
Comparison at order $-p$ gives $c_\theta=c_\theta^p$, and properness
excludes a polynomial part. Conversely, the partial fractions give
$D_Z^{[b-1]}R=R^b$ for every such $b$, since $c_\theta^b=c_\theta$
and $(-1)^{b-1}=1$ in $k$.

In particular $A^B=D_Z^{[B-1]}(AP^{B-1})$. If $\mathbf v\in E_{\mathbf U}(A)$,
then $B\mathbf v$ occurs on the left. Differentiation in $Z$ introduces no
new $\mathbf U$-exponent. By the identity
\begin{equation}\label{eq:digit-product}
                    P^{B-1}=\prod_{j=0}^{J-1}(P^{p^j})^{p-1},
\end{equation}
there exist $\mathbf v'\in E_{\mathbf U}(A)$ and $\mathbf v_{j\ell}\in E_{\mathbf U}(F)$ such that
\begin{equation*}
          B\mathbf v=\mathbf v'+\sum_{j=0}^{J-1}p^j\sum_{\ell=1}^{p-1}\mathbf v_{j\ell}.
\end{equation*}
Each coordinate of $\mathbf v'$ is nonnegative and strictly less than $B$.
Thus $\mathbf v$ is the ceiling in \eqref{eq:support}.
\end{proof}

Fix $q=p^j$ with $j\Ge0$ and $q\Le m$. In the decomposition
\begin{equation}\label{eq:decompose}
 F=\sum_{r=0}^{q-1}Y^rP_r(\mathbf U,Y^q),\qquad
 A=\sum_{r=0}^{q-1}Y^rA_r(\mathbf U,Y^q),
\end{equation}
we have $P_r,A_r\in k[\mathbf U,Z]$. By independence of $1,Y,\ldots,Y^{q-1}$
over $k(\mathbf U,Y^q)$, the quotient $A/F$ lies in $k(\mathbf U,Y^q)$ exactly when
the tuples $(A_r)$ and $(P_r)$ are proportional over $k(\mathbf U,Z)$.

\begin{definition}\label{def:space}
The \emph{residue space} $V_q$ is the $\F_p$-space of $A\in k[\mathbf U,Y]$ satisfying
$A_rP_t=A_tP_r$ for all $r,t$ and, for every $P_r\ne0$,
\begin{equation}\label{eq:space}
 \deg_Z A_r<\deg_Z P_r,\qquad E_{\mathbf U}(A_r)\subseteq\mathcal S,\qquad
 D_Z^{[p-1]}(A_rP_r^{p-1})=A_r^p.
\end{equation}
\end{definition}
In particular $P_r=0$ implies $A_r=0$. Every $A\in V_q$ has
$Y$-degree less than $m$ and individual $\mathbf U$-degrees at most $d$.
For any $P_r\ne0$ put $\rho_A=A_r/P_r$. Then $A/F=\rho_A(\mathbf U,Y^q)$
and the reduced denominator of $\rho_A$ divides all the $P_r$.

\begin{lemma}\label{lem:common}
The common monic separable irreducibles of the $P_r$ in $k(\mathbf U)[Z]$
are indexed by
\begin{equation}\label{eq:index}
             I_q=\{h:\deg_Y h>0,\ q_h\Le q\Le M_h\}.
\end{equation}
For $q_h\Le q$ and $\widehat h(\mathbf U,Z)=\sum_j h_j(\mathbf U)Z^j$, put
\begin{equation}\label{eq:common}
 G_{h,q}(\mathbf U,Z)=\sum_j h_j(\mathbf U)^{q/q_h}Z^j,\qquad
 G_{h,q}(\mathbf U,Y^q)=h(\mathbf U,Y)^{q/q_h}.
\end{equation}
The bijection sends $h\in I_q$ to the monic associate of $G_{h,q}$.
\end{lemma}
\begin{proof}
A polynomial $G\in k(\mathbf U)[Z]$ divides all the $P_r$ if and only if
$G(\mathbf U,Y^q)$ divides $F$ in $k(\mathbf U)[Y]$, by applying \eqref{eq:decompose}
to the quotient. Consequently a root of a common irreducible factor
has the form $\beta^q$ for a geometric root $\beta$ of a unique $h$.

If $q<q_h$, the minimal polynomial of $\beta^q$ is associated to
$\widehat h(\mathbf U,Z^{q_h/q})$. Indeed, substitution of $Y^q$ would carry a
proper factorization to one of $h$. This minimal polynomial is
inseparable. If $q\Ge q_h$, put $\eta=\beta^{q_h}$. Then
$k(\mathbf U,\eta)/k(\mathbf U,\beta^q)$ is purely inseparable, and is also separable
by Lemma~\ref{lem:specialization}. The two fields coincide. Thus the
polynomial in \eqref{eq:common}, which vanishes at $\beta^q$ and has
degree $[k(\mathbf U,\eta):k(\mathbf U)]$, is irreducible and separable. Its substitution
divides $F$ precisely when $q/q_h\Le e_h$. Distinct $h$ yield disjoint
root sets by injectivity of Frobenius.
\end{proof}

For example, over $\F_2$ take $F=(Y^2+U)^6$ with a single
parameter $U$. The factor $h=Y^2+U$ has $q_h=2$ and $M_h=12$
on the $Y$-axis. Thus $h\in I_q$ for $q=2,4,8$, even though
$8$ does not divide $12$.

\begin{lemma}\label{lem:coordinates}
For $A\in V_q$ define the coordinates $c_h(A)$ by
\begin{equation}\label{eq:coordinates}
 \frac AF=\sum_{h\in I_q}c_h(A)
           \sum_{\beta:\,h(\mathbf U,\beta)=0}\frac{1}{(Y-\beta)^q},
\end{equation}
where each geometric root occurs once in the inner sum. The map
$A\mapsto(c_h(A))_{h\in I_q}$ is an isomorphism of $\F_p$-spaces
$V_q\to\F_p^{I_q}$. Denote the preimage of the unit vector at $h$
by $A_{q,h}$. A basis of $V_q$ is computable deterministically in
$\poly(n,d,a,\log p,s^L)$ bit operations.
\end{lemma}
\begin{proof}
By \eqref{eq:space} and Lemma~\ref{lem:poles}, $\rho_A$ is proper with
simple poles and residues in $\F_p$. Its reduced denominator is
therefore a product of distinct separable irreducibles. Conjugate
poles have equal residues, since each residue belongs to the base
field. By Lemma~\ref{lem:common},
\begin{equation*}
       \rho_A=\sum_{h\in I_q}c_h(A)
                        \frac{\partial_ZG_{h,q}}{G_{h,q}}.
\end{equation*}
Substitution of $Y^q$ gives \eqref{eq:coordinates}. Uniqueness of
partial fractions gives an injective linear map.

For any $h\in I_q$, the coefficients of $G_{h,q}$ are relatively
prime in $k[\mathbf U]$ by primitivity of $\widehat h$. Thus $G_{h,q}$ divides each
$P_r$ in $k[\mathbf U,Z]$ by Gauss's lemma. Set
\begin{equation*}
                 A_r=(P_r/G_{h,q})\,\partial_ZG_{h,q}.
\end{equation*}
For $P_r\ne0$ the $Z$-degree drops and no individual $\mathbf U$-degree
increases. All residues are one. Since $E_{\mathbf U}(P_r)\subseteq E_{\mathbf U}(F)$,
Lemma~\ref{lem:poles} gives \eqref{eq:space}. Thus $A=A_{q,h}$.

The allowed coefficients in Definition~\ref{def:space} give at most
$am s^L$ scalar unknowns over $\F_p$, since the sum of the degrees
$\deg_Z P_r$ over nonzero $P_r$ is at most $m$. Frobenius on $k$ is
$\F_p$-linear with matrix obtained by powering basis elements.
Consequently coefficient comparison gives a linear system over
$\F_p$. Forming $P_r^{p-1}$ takes at most $s^{p-1}$ products of
terms, and raising $A_r$ to the $p$-th power scales exponents
and applies Frobenius to coefficients. Enumeration of the support,
construction of the system and elimination have the stated cost,
since $p\Le2^{p-1}\Le s^L$.
\end{proof}

\subsection{Separation of irreducible factors}\label{sec:separation}
The basis of $V_q$ is known, but the coordinates $c_h$ are indexed
by unknown irreducible factors. We recover their values on the basis
one weight at a time by testing divisibility in $k(\mathbf U)[Y]$.

\begin{lemma}\label{lem:division}
For $P\in k[\mathbf U,Y]$ of individual degrees at most $d(d+1)$ with $\tau$
terms, divisibility by $F$ in $k(\mathbf U)[Y]$ can be decided deterministically
in $\poly(n,d,a,\log p,\tau,s^L)$ bit operations. For a sum
$\sum_{j=1}^t\lambda_j P_j$ of such polynomials with
$\lambda_j\in k$, the same bound gives linear equations over $k$
for divisibility in the unknowns $\lambda_j$, with
$\tau=t+\sum_{j=1}^t|E(P_j)|$.
\end{lemma}
\begin{proof}
Put $\delta=d(d+1)$ and $c=[Y^m]F$. Since $B\Ge d+1$,
we have $B^2>\delta$. For the reversed polynomials
$F^*=Y^mF(\mathbf U,Y^{-1})$ and $P^*=Y^{\delta}P(\mathbf U,Y^{-1})$, compute
\begin{equation*}
              R=P^*(F^*)^{B^2-1}\bmod Y^{\delta-m+1}.
\end{equation*}
If $P=FQ$ in $k(\mathbf U)[Y]$, then $Y^{\delta-m}Q(\mathbf U,Y^{-1})$ is a polynomial
of degree at most $\delta-m$. Since $(F^*)^{B^2}\equiv c^{B^2}\bmod Y^{B^2}$, it
follows that $R=c^{B^2}Y^{\delta-m}Q(\mathbf U,Y^{-1})$. The necessary and sufficient
condition is therefore the polynomial identity
\begin{equation*}
                     c^{B^2}P=FY^{\delta-m}R(\mathbf U,Y^{-1}),
\end{equation*}
as $c$ is a unit of $k(\mathbf U)$.

Since $B^2=p^{2J}$, the expansion in \eqref{eq:digit-product} uses
at most $s^{2L}$ products of terms for $(F^*)^{B^2-1}$. Frobenius
powers preserve the number of terms, and $B^2\Le(pd)^2$ gives exponent
lengths $O(\log(2pd))$. Both sides of the test are linear
in $P$. Computing them on the given polynomials and comparing
coefficients on the union of the resulting supports proves both
claims.
\end{proof}

For fixed $q$ the weights in \eqref{eq:index} define a filtration
of $V_q$ by
\begin{equation}\label{eq:filtration}
 V_q(M)=\bigcap_{h\in I_q,\ M_h<M}\ker c_h,
                     \qquad q\Le M\Le m+1.
\end{equation}
Its endpoints are $V_q(q)=V_q$ and $V_q(m+1)=0$.

\begin{lemma}\label{lem:tests}
Let $q\Le M\Le m$, $A\in V_q$ and $b\in\F_p$.
Consider the condition on $A'\in V_q(M)$
\begin{equation}\label{eq:value-test}
 F\mid A'\bigl(D_Y^{[M-q]}A-bD_Y^{[M]}F\bigr)^q
                              \quad\text{in }k(\mathbf U)[Y].
\end{equation}
This holds if and only if $c_h(A')=0$ for every $h\in I_q$ with
$M_h=M$ and $c_h(A)\ne b$. In particular, for $A=0$ and $b=1$
the solution space is $V_q(M+1)$.
\end{lemma}
\begin{proof}
For any $A'\in V_q$ and $P\in k(\mathbf U)[Y]$, the condition $F\mid A'P^q$ is equivalent
to the vanishing of $P$ at every geometric root of every $h$ with
$c_h(A')\ne0$. Indeed, by \eqref{eq:coordinates} these are precisely
the poles of $A'/F$, all of order $q$.

Now let $A'\in V_q(M)$ and put $P=D_Y^{[M-q]}A-bD_Y^{[M]}F$.
At each pole $\beta$ of $A'/F$, the order of $A$ is at least
$M_h-q$ by \eqref{eq:coordinates}. If $M_h>M$, both terms of $P$
vanish at $\beta$. If $M_h=M$, comparison at order $M-q$ in
$A=F(A/F)$ gives
\begin{equation*}
    P(\beta)=(c_h(A)-b)(D_Y^{[M]}F)(\beta).
\end{equation*}
The last factor is nonzero. This proves the criterion. For $A=0$
and $b=1$ it removes every coordinate of weight $M$.
\end{proof}

\begin{lemma}\label{lem:units}
For every power $q\Le m$ of $p$, the list of pairs
$(A_{q,h},M_h)$ indexed by $h\in I_q$ can be computed deterministically in
$\poly(n,d,a,\log p,s^L)$ bit operations.
\end{lemma}
\begin{proof}
Fix $q$ and compute a basis $T_1,\ldots,T_t$ of $V_q$ by
Lemma~\ref{lem:coordinates}. There is nothing to compute if
$t=0$. Otherwise start with $V_q(q)=V_q$ and apply
\eqref{eq:value-test} with $A=0$ and $b=1$ successively for
$M=q,\ldots,m$ to obtain \eqref{eq:filtration}.
The classes of the $A_{q,h}$ of weight $M$ form a basis of
$V_q(M)/V_q(M+1)$. Each test descends to the quotient since
its solution space contains $V_q(M+1)$ by Lemma~\ref{lem:tests}.

Start with each nonzero quotient and the empty tuple. At step $j$,
$1\Le j\Le t$, replace each surviving subspace by its $p$ separate
intersections with the solution spaces for $A=T_j$, one for each
$b\in\F_p$. Discard zero intersections and append the corresponding
$b$ to the tuple of each remaining intersection. By induction, the
subspace for a tuple $(b_1,\ldots,b_j)$ has as basis
the classes associated to the $h$ of weight $M$ satisfying
$c_h(T_i)=b_i$ for $1\Le i\Le j$. Thus at most $t$ subspaces survive
at any stage, summed over the weights.

The functionals $c_h$ are distinct, so their values on the whole
basis separate them. The final tuples are the rows of the invertible
matrix $(c_h(T_j))_{h,j}$, each with its weight. Its inverse expresses
the $A_{q,h}$ in the computed basis.

There are at most $m$ powers and $t=|I_q|\Le m$. Each basis vector
has at most $(d+1)s^L$ terms. Hasse derivatives and Frobenius powers
do not increase this number. Each test uses a bounded number of
products per basis vector, with individual degrees at most
$d+qd\Le d(d+1)$. Thus $\tau=\poly(d,s^L)$ across the whole basis.
Lemma~\ref{lem:division} supplies the linear systems,
which are solved over $\F_p$ in the given basis of $k$. The number
of trials per subspace is $p\Le s^L$.
\end{proof}

A factor can index several spaces on one axis. Its numerator at the
least admissible power identifies the same factor on other axes.

\begin{lemma}\label{lem:matching}
The numerators of Lemma~\ref{lem:units} on all axes can be
partitioned by their irreducible factors over $k$ in
$\poly(n,d,a,\log p,s^L)$ deterministic bit operations. The partition
gives $e_h$ for each $h$ and, whenever $\deg_{X_i} h>0$, the power
$q_{i,h}$ from \eqref{eq:weights} and the numerator
\begin{equation}\label{eq:minimal}
                       A^*_{i,h}=\frac Fh D_i^{[q_{i,h}]}h.
\end{equation}
\end{lemma}
\begin{proof}
On one axis different weights distinguish factors. For two entries
$A_{q,h},A_{q',g}$ of the same weight $M$ in
Lemma~\ref{lem:units}, we have $q,q'\Le M$ and
\begin{equation*}
 h=g\quad\Longleftrightarrow\quad
 F\nmid A_{q,h}\bigl(D_Y^{[M-q']}A_{q',g}\bigr)^q
                                      \quad\text{in }k(\mathbf U)[Y].
\end{equation*}
Both here and across axes we use the pole criterion in the proof of
Lemma~\ref{lem:tests}. With $A'=A_{q,h}$ it suffices to evaluate
the indicated derivative at the roots of $h$. There $A_{q',g}$ has
order $M-q'$ if $g=h$ and at least $M$ otherwise.

In each class the smallest power is $q_h$ by \eqref{eq:index}, so
$e_h=M/q_h$. At this power $G_{h,q_h}=\widehat h$. Taking the coefficient of
$T^{q_h}$ in $\widehat h(\mathbf U,Y^{q_h}+T^{q_h})$ gives
$D_Y^{[q_h]}h=(\partial_Z\widehat h)(\mathbf U,Y^{q_h})$. Thus
$A_{q_h,h}=A^*_{i,h}$ by the construction in
Lemma~\ref{lem:coordinates}.

For $i\ne j$ take $h,g$ with $\deg_{X_i} h>0$ and $\deg_{X_j} g>0$.
Put $q=q_{i,h}$ and $M=e_hq$. Then
\begin{equation*}
 h=g\quad\Longleftrightarrow\quad
 F\nmid A^*_{i,h}\bigl(D_i^{[M-q]}A^*_{j,g}\bigr)^q
                                \quad\text{in }k(\mathbf X_{-i})[X_i].
\end{equation*}
Now take $A'=A^*_{i,h}$. For $g\ne h$ the numerator $A^*_{j,g}$ is divisible by
$h^{e_h}$ and hence has order at least $M$ at every $X_i$-root
of $h$. For $g=h$ the derivative $D_j^{[q_{j,h}]}h$ is nonzero by
separability on axis $j$ and has smaller $X_j$-degree than $h$.
It is therefore relatively prime to $h$ over $k(\mathbf X_{-i})$ by
primitivity and Gauss's lemma. Thus $A^*_{j,h}$ has order exactly
$M-q$ at each such root, proving the equivalence.

Every nonconstant factor occurs on at least one axis. There are at
most $Nd^2$ entries, since each axis has at most $d$ powers and each
power contributes at most $d$ numerators.
Each tested product has individual degrees at most $d+d^2$ and at
most $(d+1)^2s^{2L}$ terms. The cost follows by applying
Lemma~\ref{lem:division} to each pair of entries.
\end{proof}

\subsection{Specialization}\label{sec:specialization}
A specialization can identify several geometric roots, and the
corresponding terms in a logarithmic derivative can cancel in
characteristic $p$. The sum taken separately for each multiplicity
detects every such identification. For $1\Le M\Le m$, let $Q_M$
be the largest power of $p$ dividing $M$ and define
\begin{equation}\label{eq:collision-sum}
 C_M(F)=\sum_{h:\,M_h=M}A_{Q_M,h}
       =F\sum_{\beta:\,\ord_\beta F=M}\frac{1}{(Y-\beta)^{Q_M}},
\end{equation}
where $\ord_\beta F$ denotes root multiplicity in $Y$, and each
distinct geometric root occurs once. The equality follows from
\eqref{eq:coordinates}, since $q_h\mid Q_M$ when $M_h=M$.
In particular Lemma~\ref{lem:units} computes $C_M(F)$ on the
given axis without any comparisons between powers or axes.

\begin{lemma}\label{lem:collision}
Let a bar denote specialization of one variable of $\mathbf U$ to a value
in $k$ for which $\deg_Y\overline F=m$. The number of distinct
geometric roots in $Y$ is preserved if and only if
\begin{equation}\label{eq:collision}
          \overline{C_M(F)}=C_M(\overline F)\qquad(1\Le M\Le m).
\end{equation}
\end{lemma}
\begin{proof}
For $M_h=M$ and $q=Q_M$, Lemma~\ref{lem:coordinates} gives
\begin{equation*}
       \frac{A_{q,h}}{F}
             =\frac{(\partial_ZG_{h,q})(\mathbf U,Y^q)}{G_{h,q}(\mathbf U,Y^q)}.
\end{equation*}
The denominator remains nonzero by \eqref{eq:common} and preservation
of degree. With repetitions, the roots of $\overline G_{h,q}$ are
the $(q/q_h)$-th powers of those of $\overline{\widehat h}$. Thus the
specialized logarithmic derivative contributes $(Y-\beta)^{-q}$ once
for every entry $\beta$ of weight $M$ arising from $h$ in the
partition of Lemma~\ref{lem:specialization}. This expression is
valid even if a repeated term has total coefficient zero in $k$.

If no roots merge, summing over $h$ gives
$\overline{C_M(F)}/\overline F=C_M(\overline F)/\overline F$ for
each $M$. Otherwise let $\delta$ be a root obtained by merging
at least two entries and take $M=\ord_\delta\overline F$. All entries
at $\delta$ had weights strictly below $M$. Hence
$\overline{C_M(F)}/\overline F$ is regular there, whereas
$C_M(\overline F)/\overline F$ has a pole of order $Q_M$ with leading
coefficient one.
\end{proof}

\begin{lemma}\label{lem:exceptional}
At most $d+2d^3$ values of a single parameter in $\mathbf U$ lower the
$Y$-degree of $F$ or the number of distinct geometric roots in $Y$.
\end{lemma}
\begin{proof}
As $h$ ranges over the distinct factors of positive $Y$-degree, put
\begin{equation*}
  q_*=\max_h q_h,\qquad P(\mathbf U,Z)=\prod_h G_{h,q_*}(\mathbf U,Z).
\end{equation*}
By \eqref{eq:common} the roots of $P$ are exactly the $q_*$-th powers of the
distinct geometric roots of $F$, each once. Thus
$\deg_Z P\Le d$. In each parameter the degree is at most $d^2$,
since $q_*\Le d$ and the corresponding degrees of the distinct
factors sum to at most $d$.

Consider the polynomial
\begin{equation*}
              E=([Y^m]F)\,\Res_Z(P,\partial_ZP).
\end{equation*}
It is nonzero by separability and has degree at most $d+2d^3$ in the
parameter, by the Sylvester determinant of order at most $2d-1$.
When $E$ remains nonzero, every $h$ retains its $Y$-degree and $P$
retains its $Z$-degree. The specialized $P$ has no common root with
its derivative. The description of its roots with repetitions now
precludes any merger. The bound follows by regarding $E$ as a
univariate polynomial over the field of the other parameters.
\end{proof}

\begin{lemma}\label{lem:center}
Given the $W$ points in \eqref{eq:points}, a separating center can
be found deterministically in $\poly(n,d,a,\log p,s^L)$ bit
operations without univariate factorization.
\end{lemma}
\begin{proof}
Assign the coordinates successively, requiring the specialization of
$F$ to remain nonzero. For each $i$ maintain also the specialization
omitting the assignment of $X_i$ and require it to retain its original
degree and number of distinct geometric roots in $X_i$.

For each trial value of the next coordinate test nonvanishing and
degrees directly. For every affected axis compute the sums in
\eqref{eq:collision-sum} before and after the assignment and compare
their coefficient tables as in \eqref{eq:collision}. By
Lemma~\ref{lem:collision} these tests are necessary and sufficient.
Keeping the current specialization of $F$ nonzero excludes at most
$d$ values. Together with this condition,
Lemma~\ref{lem:exceptional} bounds the total number excluded by
$d+N(d+2d^3)<W$. Hence the assignment extends to all coordinates.
The resulting point satisfies Definition~\ref{def:center}. All
specializations have at most $s$ terms, and the cost follows from
Lemma~\ref{lem:units} and the polynomial bound on $W$.
\end{proof}

At the separating center $\boldsymbol{\alpha}$, write $P|_i$ for
the restriction of $P$ to the $i$-th coordinate line. For univariate
polynomials write $\ord_u P$ for the multiplicity of $u$ in $P$,
with $\ord_u 0=+\infty$. For the numerator in \eqref{eq:minimal},
a label $(i,u)$ belongs to $h$ precisely when
\begin{equation}\label{eq:assignment}
                  \ord_u(A^*_{i,h}|_i)<\ord_u F_i.
\end{equation}
Indeed, $\widehat h(\boldsymbol{\alpha}_{-i},Z)$ has only simple
roots. The restriction of $A^*_{i,h}/F=D_i^{[q_{i,h}]}h/h$ therefore has
poles of order $q_{i,h}$ at the roots of $h|_i$ and is regular elsewhere.
The numerator $A^*_{i,h}$ has at most $ms^L$ terms.
To obtain a lifting equation with at most $s$ terms as required by
Definition~\ref{def:data}, we group the terms of $F$ by their
exponents modulo powers of $p$.

\begin{lemma}\label{lem:sparse}
Given $F,\boldsymbol{\alpha}$, a label $(i,u)$ of $h$ and the integers $q=q_{i,h}$
and $e=e_h$, a polynomial $S$ with at most $s$ terms and individual
degrees at most $d$ satisfying \eqref{eq:simple} is computable in
$\poly(n,s,d,a,\log p)$ deterministic bit operations.
\end{lemma}
\begin{proof}
Write $e=rw$ with $r$ the largest power of $p$ dividing $e$, and
put $Q=qr$. For each input term take the least nonnegative residues
$\mathbf b\in\{0,\ldots,r-1\}^{N-1}$ of the $\mathbf U$-exponents
modulo $r$ and $c\in\{0,\ldots,Q-1\}$ of the $Y$-exponent modulo $Q$.
Grouping terms with the same residues gives
\begin{equation}\label{eq:groups}
       F(\mathbf U,Y)=\sum_{\mathbf b,c}\mathbf U^{\mathbf b}Y^c
                                B_{\mathbf b,c}(\mathbf U,Y^q)^r.
\end{equation}
A term
$\lambda \mathbf U^{r\mathbf j+\mathbf b}Y^{Q\ell+c}$ contributes
$\lambda^{1/r}\mathbf U^{\mathbf j}Z^\ell$ to $B_{\mathbf b,c}$, uniquely
since Frobenius is bijective on $k$. To prove divisibility,
consider the same decomposition of $F/h^e$. Multiplication by
$h^e=(\widehat h(\mathbf U,Y^q)^w)^r$ preserves each residue class
and multiplies its group polynomial by $\widehat h^w$. By uniqueness,
$\widehat h^w$ divides every $B_{\mathbf b,c}$ in $k[\mathbf U,Z]$.

Let $\beta$ be the class of $V$ in $k[V]/(u(V))$ and put
$\gamma=\beta^q$. At $\gamma$ each $B_{\mathbf b,c}(\boldsymbol{\alpha}_{-i},Z)$
has order at least $w$, with equality for some pair. Otherwise
each term of \eqref{eq:groups} on the line would be divisible by
\begin{equation*}
            (Y^q-\gamma)^{r(w+1)}=(Y-\beta)^{qe+Q},
\end{equation*}
contradicting $\ord_\beta F_i=qe$. Select such a pair by expansion
at $\gamma$ and take $S=D_Z^{[w-1]}B_{\mathbf b,c}$. By
\eqref{eq:hasse} at least one of the $w$ factors $\widehat h$ remains
undifferentiated in every term, so $\widehat h\mid S$. Moreover,
\begin{equation*}
 (\partial_Z S)(\boldsymbol{\alpha}_{-i},\gamma)
        =w(D_Z^{[w]}B_{\mathbf b,c})(\boldsymbol{\alpha}_{-i},\gamma)\ne0,
\end{equation*}
since $p\nmid w$. The same holds for all conjugates of $\beta$.

Only the nonempty groups are formed. Taking coefficient roots by
inverse Frobenius, computing the orders in $k[V]/(u)$ and applying
the Hasse derivative have the asserted cost since $r,Q\Le d$.
Each input term yields at most one term of $S$ and no individual
degree increases.
\end{proof}

For $F=(Y^2+U)^6$ over $\F_2$ and the center $(U,Y)=(0,1)$,
the $Y$-axis gives $r=2$, $w=3$ and $Q=4$. All terms lie in one
group with $B_{0,0}(U,Z)=(Z+U)^3$. Thus $S=D_Z^{[2]}B_{0,0}=Z+U$
has a simple root in $Z$ at $U=Z=0$ even though $\partial_Y F=0$.

\begin{lemma}\label{lem:finite}
If $k$ contains the given $W$ points of \eqref{eq:points}, the
factorization \eqref{eq:reconstruction} over $k$ can be computed
deterministically with at most $N$ univariate factorizations of
degrees at most $d$ over $k$ and $\poly(n,d,a,\log p,s^L)$ further
bit operations. The division-free circuits over $k$ have constant
depth and polynomial size and formal degree in $n,s,d$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:matching} and~\ref{lem:center} on $F$.
Factor each $F_i$ once and apply \eqref{eq:assignment} by univariate
division after specializing the computed numerators. The resulting
partition, powers and multiplicities, together with the equations
from Lemma~\ref{lem:sparse}, give the data of
Definition~\ref{def:data}. Lemma~\ref{lem:reconstruction}
applies with the original sparsity bound $s$ on the equations. It
gives the scalar $F(\boldsymbol{\alpha})$ and the normalized irreducibles with
the stated circuit bounds in $\poly(n,s,d)$ field operations.
\end{proof}

\subsection{Descent to the prime field}
A separating center need not exist over $\F_p$. For example,
$(X^p-Y)(Y^p-X)$ has two distinct geometric roots in $X$ over
$\F_p(Y)$, but both specialize to $b$ whenever $Y=b\in\F_p$.
Over the extension used for separation and interpolation, an
irreducible factor over $\F_p$ may split into a Frobenius orbit
of factors. Normalization at the center introduces one scalar per orbit.

\begin{lemma}\label{lem:field}
A field $k$ of degree $a=\max\{1,\lceil\log_p W\rceil\}$ over
$\F_p$, a power basis with multiplication table and $W$ distinct
points of $k$ can be constructed deterministically in
$\poly(n,d,\log p)$ bit operations. For $p\Ge W$ one may take
$k=\F_p$. Otherwise $|k|<W^2$.
\end{lemma}
\begin{proof}
If $p\Ge W$, use the first $W$ residues. In the remaining case
$W\Le p^a<pW<W^2$. The roots of $Z^{p^a}-Z$ in an algebraic
closure form a field of order $p^a$, by separability and closure
under field operations. Each proper subfield is the root set of
$Z^{p^i}-Z$ for a proper divisor $i$ of $a$. Their union has size
at most $\sum_{i=1}^{\lfloor a/2\rfloor}p^i<p^a$, so some element
has degree $a$.

It therefore suffices to enumerate monic polynomials of degree $a$
over $\F_p$ and test divisibility by the monic polynomials of degrees
$1$ through $\lfloor a/2\rfloor$. Both enumerations have length
polynomial in $W$. Reduction modulo the first irreducible found
gives the multiplication table, and enumeration in the power basis
supplies the points.
\end{proof}

In the univariate step, the fixed space method of
\citet{Ber67,Ber70} with the $p$-th power map restricts the search
for values to $\F_p$ even over an extension.

\begin{lemma}\label{lem:finite-univariate}
Over $k$, complete factorization of a nonzero univariate polynomial
of degree at most $d$ takes $\poly(d,a,p)$
deterministic bit operations.
\end{lemma}
\begin{proof}
Set aside the leading coefficient. If the input is nonconstant,
normalize it to a monic polynomial $g$ and compute the kernel
of $x\mapsto x^p-x$ on $k[Y]/(g)$ over $\F_p$. Write
$g=\prod_j u_j^{b_j}$ with distinct monic irreducibles $u_j$.
By the Chinese remainder theorem the kernel has one copy of $\F_p$
per component. A fixed element modulo $u_j^{b_j}$ reduces to a
scalar in $\F_p$ modulo $u_j$. The difference is a Frobenius-fixed
nilpotent, hence zero.

For every kernel basis element $v$ and $c\in\F_p$, split each current
factor by its gcd with $v-c$ and the complementary quotient, discarding
constants. The gcd retains a primary power in full when $v$ has value
$c$ on that component and omits it otherwise. Any two components have different
values on some basis element, since the kernel contains all indicator
vectors. These gcds therefore separate the primary powers $u_j^{b_j}$.

As long as the derivative of a primary power vanishes, extract its
$p$-th root by dividing exponents by $p$ and applying
$x\mapsto x^{p^{a-1}}$ to the coefficients. The remaining exponent
is prime to $p$ by separability of $u_j$. Division by the gcd with
the derivative now gives $u_j$, and the original degree of the
primary power divided by $\deg u_j$ gives $b_j$. The linear system
has dimension at most $ad$. Only the search over $c$ requires
$p$ trials.
\end{proof}

An orbit product of the normalized factors in \eqref{eq:reconstruction}
is a scalar multiple of an irreducible over $\F_p$. Its coordinates
in a basis of $k$ recover an associate over $\F_p$ directly.

\begin{lemma}\label{lem:orbits}
Let $F\in\F_p[\mathbf X]$ and let $b_1=1,b_2,\ldots,b_a$ be the given
basis of $k$ over $\F_p$. Given a separating center $\boldsymbol{\alpha}\in k^N$ and the
factorization over $k$ of Lemma~\ref{lem:reconstruction}, one
can compute the complete factorization over $\F_p$ deterministically
in $\poly(n,s,d,a,\log p)$ bit operations. The division-free output circuits
over $\F_p$ have depth $O(\log(2+nsd))$ and size and formal degree
polynomial in $n,s,d,a$.
\end{lemma}
\begin{proof}
Let $\sigma$ act on coefficients by $x\mapsto x^p$ and fix the
variables. Since $\sigma F=F$, it permutes the associate classes
of irreducible factors over $k$ and preserves their multiplicities.
For each normalized factor $h^\circ=h/h(\boldsymbol{\alpha})$, choose
an axis $i$ on which its restriction is nonconstant. Apply $\sigma$
to the circuit constants and then restrict the resulting polynomial
$\sigma(h^\circ)$ to the $i$-th line through the original point
$\boldsymbol{\alpha}$. If $g$ is associated to $\sigma(h)$, this
restriction is proportional to that of $g^\circ$. No other factor
has this property, since distinct factors of positive $X_i$-degree
have disjoint root sets on the line by Lemma~\ref{lem:specialization}.
The formal degree bound lets us compare these restrictions in
polynomial time using dense univariate arithmetic over $k$.

For each orbit $\mathcal O$, let $r$ be the product of its irreducible
representatives normalized to have leading coefficient one in a fixed
monomial order. Frobenius permutes these representatives, so
$r\in\F_p[\mathbf X]$. A proper nonconstant divisor over $\F_p$ would select
a proper nonempty invariant subset of $\mathcal O$ by unique
factorization over $k$. Thus $r$ is irreducible over $\F_p$.

Expand the normalized product in the given basis,
\begin{equation*}
 r^\circ=\prod_{h\in\mathcal O}h^\circ=\frac{r}{r(\boldsymbol{\alpha})}
         =\sum_{j=1}^a b_j r_j,\qquad r_j\in\F_p[\mathbf X].
\end{equation*}
Each $r_j$ is $r$ times the $j$-th coordinate of
$1/r(\boldsymbol{\alpha})$. Since $r^\circ(\boldsymbol{\alpha})=1$,
we can find $j$ with $r_j(\boldsymbol{\alpha})\ne0$ by evaluation.
Output $r_j=r_j(\boldsymbol{\alpha})r^\circ$ with the common
multiplicity of the factors in the orbit. Divide $F(\boldsymbol{\alpha})$
by the product of the chosen values $r_j(\boldsymbol{\alpha})$
raised to their multiplicities. The scalar lies in $\F_p$ since
$F$ and the output factors do.

To compute the $r_j$, start with the circuit for $r^\circ$, a product
of at most $nd$ constant-depth circuits of polynomial size and formal
degree in $n,s,d$. Balance every product as a binary tree. This
preserves formal degree and gives depth $O(\log(2+nsd))$. Represent
each gate by its $a$ coordinate polynomials. Expand constants in
the basis and place variables in the first coordinate. Sums are
coordinatewise, and a binary product is given by
\begin{equation*}
    z_\ell=\sum_{i,j}m_{ij\ell}x_i y_j,\qquad
    b_i b_j=\sum_\ell m_{ij\ell}b_\ell,\qquad m_{ij\ell}\in\F_p.
\end{equation*}
Each product uses constant depth and polynomially many wires in $a$,
since sums have unbounded fan-in. At a gate of formal degree $w$
each coordinate has formal degree at most $2w-1$ by induction. At a
product the bounds for the two inputs sum to $2w-2$, with one further
unit for the structure constant. At a sum the maximum suffices.
These operations produce all the coordinate circuits within the
stated bounds.
\end{proof}

\Needspace{5\baselineskip}
\pdfbookmark[2]{Proof of Theorem 2}{proof.prime}
\begin{proof}[Proof of Theorem~\ref{thm:prime}]
Remove the monomial in \eqref{eq:monomial}. A constant remainder
gives the scalar directly. Otherwise take the field of
Lemma~\ref{lem:field}, with $a=O(\log(2+n+d))$. Apply
Lemma~\ref{lem:finite}, using Lemma~\ref{lem:finite-univariate}
for at most $n$ univariate factorizations. Apply Lemma~\ref{lem:orbits}
and restore the variable factors. Since $a=O(\log(2+n+d))$, the
circuit size and formal degree are polynomial in $n,s,d$.

Since $p\Le s^L$ for a nonconstant remainder, the univariate cost is
absorbed in the bound of Lemma~\ref{lem:finite}. Including
monomials, the bit cost for arbitrary $p$ is
\begin{equation}\label{eq:prime-cost}
       s^{O((p-1)\lceil\log_p(d+1)\rceil)}\poly(n,d,\log p),
\end{equation}
with absolute constants. For fixed $p$ this is
$s^{O_p(\log(d+1))}\poly(n,d)$, as claimed.
\end{proof}

For $p>d$, Lemma~\ref{lem:sections} bounds the exponent of $s$
independently of $p$.

\begin{lemma}\label{lem:uniform}
Let $p$ be a prime given in binary. The factorization of
Theorem~\ref{thm:prime} requires at most $n$ univariate factorizations
over $\F_p$ of degree at most $d$ and $s^{O(d)}\poly(n,d,\log p)$
further bit operations. The total deterministic bit complexity is
$s^{O(d)}\poly(n,d,p)$ with absolute constants.
\end{lemma}
\begin{proof}
The monomial case is immediate. For $p\Le d$ the integer $J$ in
\eqref{eq:digits} satisfies $J\Ge2$, $p^{J-1}\Le d$ and
$J\Le2p^{J-2}$ by induction starting at two. Hence
$(p-1)J\Le2p^{J-1}\Le2d$. The bound \eqref{eq:prime-cost} includes
all univariate work in this case.

For $p>d$ use the field of Lemma~\ref{lem:field} and
Lemmas~\ref{lem:sections} and~\ref{lem:reconstruction},
followed by the same descent. Field elements require
$O(\log p+\log(2+n+d))$ bits, so \eqref{eq:section-cost} gives
the asserted cost apart from univariate factorization. If $p<W$,
Lemma~\ref{lem:finite-univariate} bounds even the univariate work
over $k$ by $\poly(n,d)$ bit operations. If $p\Ge W$, the calls are
over $\F_p$ itself. Charging them by the same lemma gives the bound
polynomial in the numerical value of $p$.
\end{proof}

\section{Output size}\label{sec:output}
Theorems~\ref{thm:rational} and~\ref{thm:prime} return one circuit
per distinct irreducible factor. We compare the length of this output
with the cost of listing all divisors or expanding each irreducible
in the monomial basis.

\subsection{Divisor enumeration}
The monomial $\prod_i X_i^d$ alone has $(d+1)^n$ divisors up to
scalars. After removing the largest monomial divisor $M(f)$,
\citet[Theorem~1.8]{CS26} bound both the number of irreducible
factors counted with multiplicities and the number of divisors.
In characteristic zero or greater than $d$, the divisor bound
also follows from the list size in \citet[Theorem~1.1 and
Remark~1.5]{BKRS26}. We give an entropy proof of both inequalities.

\begin{lemma}\label{lem:count}
Write $F=f/M(f)=c\prod_h h^{e_h}$ over the input field and let
$\tau(F)$ count divisors up to nonzero scalars. Then
\begin{equation}\label{eq:count}
      \sum_h e_h\Le d\log s,\qquad
      \tau(F)=\prod_h(e_h+1)\Le s^d.
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathbf Z=(Z_1,\ldots,Z_n)$ be uniform on $E(F)$, retaining
zero coordinates for variables absent from $F$. Let
$\mathsf H$ denote entropy in bits. For a finite law with probabilities
$p_x$ its entropy is $-\sum_{p_x>0}p_x\log p_x$. Conditional entropy
is the average entropy of the conditional laws.

For each $h$, put $I_h=\{i:\deg_{X_i} h>0\}$. Its complement
$I_h^c$ is taken in $\{1,\ldots,n\}$.
Fix a value of $\mathbf Z_{I_h^c}$ of positive probability. Collect the terms with
these exponents as the coefficient of a monomial in the variables
indexed by $I_h^c$.
That coefficient is divisible by $h$ since $h$ is independent of
the outside variables. It is nonzero and cannot be a monomial, since
the only irreducible divisors of monomials are variables up to
scalars. Thus the conditional distribution is uniform on at least
two points.

Expand the conditional entropy in coordinate order by the chain rule
and drop the conditions on the later outside variables. This gives
\begin{equation*}
   1\Le\mathsf H(\mathbf Z_{I_h}\mid \mathbf Z_{I_h^c})
           \Le\sum_{i\in I_h}\mathsf H(Z_i\mid Z_1,\ldots,Z_{i-1}).
\end{equation*}
The chain rule follows by taking expected negative logarithms in the
product of successive conditional probabilities. Removing conditions
can only increase entropy by concavity of $-x\log x$.

By additivity of degree each coordinate occurs in at most $d$ of
the sets $I_h$ counted with multiplicities. Consequently
\begin{equation*}
 \sum_h e_h\Le
 \sum_{i=1}^n\biggl(\sum_{h:\,i\in I_h} e_h\biggr)
              \mathsf H(Z_i\mid Z_1,\ldots,Z_{i-1})
         \Le d\,\mathsf H(\mathbf Z)=d\log s.
\end{equation*}
Unique factorization gives $\tau(F)=\prod_h(e_h+1)$.
The estimate follows by multiplying the inequalities $e_h+1\Le2^{e_h}$
and bounding the resulting exponent by $d\log s$.
\end{proof}

\begin{lemma}\label{lem:enumeration}
After complete factorization one can list exactly one circuit over
the input field for every divisor of $F$ up to scalars. The additional
bit cost is $\tau(F)\poly(n,s,d,H)$ over $\Q$ and
$\tau(F)\poly(n,s,d,\log p)$ over $\F_p$. Including factorization,
the respective costs are $s^{O(d)}\poly(n,d,H)$ and
$s^{O(d)}\poly(n,d,p)$, the latter uniformly in $p$.
The circuits have size polynomial in $n,s,d$
and depth $O(1)$ over $\Q$ or $O(\log(2+nsd))$ over $\F_p$.
\end{lemma}
\begin{proof}
Omit the variable factors and enumerate all tuples $(b_h)_h$ with
$0\Le b_h\Le e_h$. For each tuple multiply $b_h$ copies of the
representative of $h$ for every $h$. Unique factorization gives
exactly one entry for every class. One product gate combines at
most $nd$ copies, adding at most one layer. The empty product
is represented by the constant one. The total bit bounds follow
from Theorem~\ref{thm:rational}, Lemma~\ref{lem:uniform} and
the estimate $\tau(F)\Le s^d$ in Lemma~\ref{lem:count}.
\end{proof}

For $d=p-1$ over $\F_p$, the polynomial
$\prod_{i=1}^n(X_i^{p-1}-1)$ has $s=2^n$ terms and $nd$ distinct
linear factors $X_i-c$ with $c\in\F_p^\times$. Thus $\tau(F)=s^d$
in \eqref{eq:count}. To enumerate the divisors of $f$, multiply each
entry by each monomial divisor of $M(f)$ and charge the extra output
separately.

\subsection{Lower bounds for binary exponents}
The input length $\ell_{\mathrm{in}}$ includes the term table
in \eqref{eq:encoding} and the binary header. The degree $d$ can be
exponential in $\ell_{\mathrm{in}}$.
Even when the irreducibles are given by circuits, an explicit list
needs at least one bit for each distinct factor.

\begin{lemma}\label{lem:length}
Over a fixed $\F_p$ the worst-case bit cost of complete factorization
is at most $2^{O_p(\ell_{\mathrm{in}})}$. A family of two-term univariate inputs
requires $2^{\Omega_p(\ell_{\mathrm{in}})}$ output bits.
\end{lemma}
\begin{proof}
For $d\Ge1$ the exponent table takes at least $sn\log(d+1)$ bits.
The logarithm of the bound in Theorem~\ref{thm:prime} is
$O_p(\log(2s)\log(d+1)+\log(2n))=O_p(\ell_{\mathrm{in}})$. Constants are immediate.

For $m\Ge1$ the polynomial $Y^{p^m}-Y$ has length $\Theta_p(m)$
and derivative $-1$. Its $p^m$ distinct roots form the field with
$p^m$ elements as in Lemma~\ref{lem:field}. Each root has degree
at most $m$ over $\F_p$. There are therefore at least $p^m/m$
distinct irreducibles, proving the lower bound.
\end{proof}

\begin{lemma}\label{lem:length-rational}
For infinitely many $d$, a two-term rational polynomial of degree
$d$ and bit length $\ell_{\mathrm{in}}=\Theta(\log d)$ has at least
$\exp(\Omega(\log d/\log\log d))$ distinct irreducible factors.
Consequently no algorithm can list the irreducibles as circuits in
worst-case quasipolynomial time in $\ell_{\mathrm{in}}$ over $\Q$.
\end{lemma}
\begin{proof}
Let $d$ be the product of the first $r$ primes. The cyclotomic
factorization $X^d-1=\prod_{b\mid d}\Phi_b(X)$ gives $2^r$ pairwise
coprime nonconstant factors over $\Q$, one for each divisor of $d$.
To bound $d$, let $\pi(x)$ count the primes up to $x$. For $t\Ge1$,
\begin{equation*}
       \frac{4^t}{2t+1}\Le\binom{2t}{t}\Le(2t)^{\pi(2t)}.
\end{equation*}
The left inequality follows by averaging the binomial coefficients.
For the right inequality, each prime power $v^j\Le2t$ contributes
$\lfloor2t/v^j\rfloor-2\lfloor t/v^j\rfloor\Le1$ to the exponent
of $v$ in $\binom{2t}{t}$. Thus the full power of $v$ dividing
the binomial coefficient is at most $2t$. Taking $t=r^2$ gives $\pi(2r^2)\Ge r$
for all sufficiently large $r$. Hence $r!\Le d\Le(2r^2)^r$ and
$\log d=\Theta(r\log r)$. The resulting lower bound exceeds
$\exp((\log\ell_{\mathrm{in}})^C)$ for every fixed $C$.
\end{proof}

\subsection{Dependence on the individual degree}
The output of Theorems~\ref{thm:rational} and~\ref{thm:prime}
has bit length polynomial in $\ell_{\mathrm{in}}$ and $d$. For $d=0$ only the
input scalar is needed. For $d\Ge1$, the input length bounds $n,s$
and, over $\Q$, $H$. There are at most $n$ variable factors and,
by Lemma~\ref{lem:count}, at most $d\log s$ other factors. Each
multiplicity is at most $d$. Both theorems bound the circuit sizes.
Theorem~\ref{thm:rational} also bounds the bit lengths of rational
constants, while each prime field constant takes $\lceil\log p\rceil$ bits.

For expanded factors and lists of all divisors, the exponent of
$\ell_{\mathrm{in}}$ must grow with $d$. The next three lower bounds hold for
every function $g\colon\mathbb Z_{\Ge0}\to\mathbb R_{>0}$ and
every constant $C>0$.

\begin{lemma}\label{lem:expanded}
For every field, $d\Ge2$ and $s=2^{m+1}$ with $m\Ge1$, there is
an $s$-term polynomial of individual degree $d$ with coefficients
in $\{1,-1\}$, no variable factor and an irreducible factor with
$(s/2)^{\log_2 d}+1$ terms. Consequently, over $\Q$ and over each
fixed $\F_p$, no algorithm can write all irreducible factors as
term tables in $g(d)\ell_{\mathrm{in}}^C$ bit operations.
\end{lemma}
\begin{proof}
Take $f$ and $h$ from \eqref{eq:gap-input} and \eqref{eq:gap-factor}.
The two products in $f$ have disjoint supports, so $s=2^{m+1}$,
and no variable divides $f$. The quotient
$h=f/\prod_{i=1}^m(X_i-1)$ is monic and linear in $Y$, hence
irreducible over every field. Choosing one power of each $X_i$
gives $d^m$ distinct monomials. Including $Y$ gives
$d^m+1=(s/2)^{\log_2 d}+1$ terms.
Fix $d$ with $\log_2 d>C$. As $m$ grows the input length is
$O_d(m2^m)$, and $d^m$ exceeds $g(d)\ell_{\mathrm{in}}^C$ for all sufficiently
large $m$.
\end{proof}

Over a fixed prime field the same obstruction applies even if the
algorithm may choose any nonconstant proper divisor.

\begin{lemma}\label{lem:one-divisor}
Fix a prime $p$. For $m\Ge2$ and $k\Ge0$, let $L=X_1+\cdots+X_m$,
$d=p^{2k+1}+1$ and $f=Y^{p+1}-L^d$. Then $f$ has individual degree
$d$ and $m^2+1$ terms. Over every extension of $\F_p$, the minimum number of terms in a
nonconstant proper divisor of $f$ is
\begin{equation*}
                      1+m\binom{m+p-2}{p-1}^{k}.
\end{equation*}
Thus even one such divisor cannot in general be output in expanded
form in $g(d)\ell_{\mathrm{in}}^C$ bit operations.
\end{lemma}
\begin{proof}
By Frobenius, $L^d=L\sum_i X_i^{d-1}$ has $m^2$ distinct monomials.
Write $e=d/(p+1)$. Then \mbox{$e=1+(p-1)\sum_{j=0}^{k-1}p^{2j+1}$}.
Over an algebraic
closure the distinct irreducible factors are $Y-\zeta L^e$ for
$\zeta^{p+1}=1$. A nonconstant proper divisor is therefore a scalar
multiple of a product of $r$ such factors, $1\Le r\Le p$. Its constant
term in $Y$ is a nonzero multiple of $L^{re}$.

Write $B(b)=\binom{m+b-1}{b}$. If $a$ has base-$p$ digits $a_i$,
then $L^a$ has $\prod_i B(a_i)$ terms. Indeed each $L^{a_i}$ has
all its multinomial coefficients nonzero modulo $p$, and the monomials
of $\prod_i (L^{a_i})^{p^i}$ determine their choices digit by digit.
For $1\Le r<p$, write $r(p-1)=(p-r)+p(r-1)$. The digit $r$ at
position zero and the pairs $p-r,r-1$ at positions $2j+1,2j+2$
do not overlap in the base-$p$ expansion of $re$. The digit formula gives
\begin{equation*}
        |E(L^{re})|=B(r)\bigl(B(p-r)B(r-1)\bigr)^k\Ge m B(p-1)^k.
\end{equation*}
Indeed, $B(r)\Ge B(1)=m$ and every monomial of degree $a+b$ is a product
of monomials of degrees $a$ and $b$. For $r=p$, Frobenius preserves the
term count of $L^e$. Including the leading term in $Y$ proves the
lower bound, attained by $Y-L^e$ over $\F_p$. Finally
$B(p-1)\Ge m$ and $\ell_{\mathrm{in}}=O_{p,k}(m^3)$. Fixing $k+1>3C$ and letting
$m$ tend to infinity proves the last assertion.
\end{proof}

For divisor enumeration, the number of multiplicity vectors alone
can force a large output. In the bound $\tau(F)\Le s^d$ of
Lemma~\ref{lem:count}, the exponent $d$ cannot be replaced by
$o(d/\log(d+1))$.

\begin{lemma}\label{lem:divisor-lower}
Over $\Q$ and over each fixed $\F_p$, arbitrarily large individual
degrees $d$ admit families with at least $s^{\Omega(d/\log d)}$
divisors of $f/M(f)$ up to scalars. Even with circuits as output,
listing all such divisors cannot be done in $g(d)\ell_{\mathrm{in}}^C$ bit operations.
\end{lemma}
\begin{proof}
Over $\Q$ take $f=\prod_{i=1}^m\prod_{j=1}^d(X_i-j)$. The univariate
coefficients are nonzero since their absolute values are positive
elementary symmetric sums. Thus $s=(d+1)^m$, and the $dm$ distinct
linear factors give $2^{dm}=s^{d/\log(d+1)}$ divisors up to scalars.

Over $\F_p$ take $d=p^t-1$ and $f=\prod_{i=1}^m(X_i^d-1)$, so
$s=2^m$. By the root calculation in Lemma~\ref{lem:length},
the $d$ roots of each univariate factor are simple and belong to the
field with $p^t$ elements. Each irreducible has degree at most $t$.
The disjoint variable sets give at least $md/t$ distinct irreducibles
and at least $2^{md/t}=s^{d/t}$ divisors up to scalars.

Both examples have nonzero constant term. For fixed $d$ the rational
coefficient lengths in the first family are $O_d(m)$, since each
coefficient is a product of $m$ members of a fixed finite set.
In both cases $\ell_{\mathrm{in}}=O_d(ms)$. Fix $d$ so that the exponent of $s$
in the lower bound exceeds $C$. Since $s$ grows exponentially in $m$,
the divisor count exceeds $g(d)\ell_{\mathrm{in}}^C$ for all sufficiently large $m$.
\end{proof}

Over $\Q$ a modification of the construction of
\citet[Theorem~3.1]{BHS26} gives a stronger lower bound than
Lemma~\ref{lem:expanded}. If $A=Vh$ and both $A$ and $V$
are sparse, then $A+YV$ is sparse and has the irreducible factor
$Y+h$ for a new variable $Y$.

\begin{lemma}\label{lem:rational-expansion}
For infinitely many $d$, there are $s$-term inputs of
Theorem~\ref{thm:rational} with $n=O(d)$ and $H=O(d\log d)$
for which a single irreducible factor has at least
$s^{\Omega(d^{1/3}/\log d)}$ terms. No algorithm can expand all
irreducible factors over $\Q$ in $s^{O(\log d)}\poly(n,d,H)$ bit operations.
\end{lemma}
\begin{proof}
Let $r\Ge3$, $u=r^3$ and $d=u+r-1$. For $1\Le i\Le r$ put
$L_i=\sum_{j=1}^{r^2}X_{ij}$. Write $\mathbf L=(L_1,\ldots,L_r)$
and let $h_u$ be the sum of all monomials of degree $u$ in $r$
variables. Let $V=\det(L_i^{r-j})_{i,j=1}^r$ and let $A$ be the
determinant obtained by replacing the first column by
$(L_1^d,\ldots,L_r^d)^{\mathsf T}$.
The alternant identity \citep[Lemma~3.3]{BHS26} gives $A=Vh_u(\mathbf L)$.
For a new variable $Y$ take
\begin{equation*}
                   f=A+YV=V\bigl(Y+h_u(\mathbf L)\bigr).
\end{equation*}
The second factor is monic and linear in $Y$, hence irreducible.
Every monomial of degree $u$ in the $u$ variables $X_{ij}$ occurs
in $h_u(\mathbf L)$ with a positive integer coefficient, since its block
degrees specify a monomial of $h_u$. Thus this factor has
$1+\binom{2u-1}{u}\Ge2^{u-1}$ terms.

In each determinant, distinct permutations give different block
degrees and hence disjoint supports. In particular, the identity permutation
in $A$ contributes a term divisible by $X_{11}^d$. No exponent exceeds
$d$, and the $Y$-degrees distinguish the two summands of $f$.
Put $b=r(r-1)/2$. In each permutation product the largest power
contributes at most $(d+1)^{r^2}$ terms. The other powers have total
degree at most $b$, so their product has at most $(r^2)^b$ terms.
Hence $s\Le2r!(d+1)^{r^2}(r^2)^b$ and $\log s=O(r^2\log r)$.
The sum of absolute coefficients is at most $2r!(r^2)^{u+b}$,
giving $H=O(d\log d)$.

Thus $u/\log s=\Omega(d^{1/3}/\log(d+1))$. Since $n=u+1$, the bound
$s^{O(\log(d+1))}\poly(n,d,H)$ is at most $2^{O(r^2\log^2 r)}=2^{o(u)}$,
whereas the factor has at least $2^{u-1}$ terms.
\end{proof}

\section{Conclusion}\label{sec:conclusion}
Theorems~\ref{thm:rational} and~\ref{thm:prime} give deterministic
algorithms that return a circuit for each irreducible factor.
The exponent of the input sparsity $s$ is $O(d)$ over $\Q$
and $O_p(\log d)$ over each fixed $\F_p$. Both algorithms identify
the factors on coordinate lines and reconstruct their circuits
by lifting simple roots.

The total length of these circuits, the multiplicities and the
scalar is polynomial in $\ell_{\mathrm{in}}$ and $d$. Expanded
factors can require $(s/2)^{\log_2 d}+1$ terms over every field
and $s^{\Omega(d^{1/3}/\log d)}$ terms over $\Q$
(Lemmas~\ref{lem:expanded} and~\ref{lem:rational-expansion}).
Sharper bounds on factor sparsity would reduce the interpolation
cost in Corollary~\ref{cor:expanded}. For circuit output we propose
the following fixed-parameter bound.

\begingroup
\theorembodyfont{\itshape}
\newtheorem*{conjecture}{Conjecture}
\begin{conjecture}
There exist a computable function $g$, an absolute constant $C$ and a
deterministic algorithm with the following property. Let $K$ be any
field and let $f\in K[X_1,\ldots,X_n]$ be nonzero, given by its $s$
nonzero terms. Put $d=\max_i\deg_{X_i}f$. The algorithm computes
the complete irreducible factorization of $f$ over $K$ in at most
$g(d)(ns)^C$ field operations, counting each call to a univariate
factorization oracle over $K$ at the degree of its input. It returns
one division-free arithmetic circuit over $K$ for each irreducible
factor up to association, its multiplicity and the corresponding scalar.
\end{conjecture}
\endgroup

\Needspace{39\baselineskip}
\appendix
\section{Expansion of the factor circuits}\label{app:expansion}
The factor circuits allow us to recover the terms of each factor
by sparse interpolation over the input field. We give the bit
cost of this conversion for both coefficient domains.

\begin{proof}[Proof of Corollary~\ref{cor:expanded}]
For a single input term the factorization is immediate. Otherwise
$s\Ge2$ and $d\Ge1$. Compute the factor circuits by
Theorem~\ref{thm:rational} over $\Q$ and by
Lemma~\ref{lem:uniform} over $\F_p$. The respective bit costs
are $s^{O(d)}\poly(n,d,H)$ and $s^{O(d)}\poly(n,d,p)$ with
absolute constants.

Excluding univariate factorization, the circuit construction takes
$s^{O(d)}\poly(n,d)$ field operations. Over $\Q$ and for $p\Ge W$
this follows from Lemmas~\ref{lem:sections}
and~\ref{lem:reconstruction}, since the input field contains
the $W$ points required in \eqref{eq:points}. For $p<W=(2+n+d)^8$
even the full bit bound above is $s^{O(d)}\poly(n,d)$.

By \citet[Theorem~1]{BSV20}, each factor has at most
$T=s^{Cd^2\lceil\log n\rceil}$ terms for an absolute integer $C$.
For interpolation, restore the original order of the $n$ variables
and use exponent vectors of length $n$. Fix a factor $g$ with
support $E(g)$ and coefficients
$g_{\mathbf a}=[\mathbf X^{\mathbf a}]g$. Since $0\Le a_i\Le d$, we have
\begin{equation*}
 e(\mathbf a)=\sum_{i=1}^n a_i(d+1)^{i-1},\qquad
 0\Le e(\mathbf a)<(d+1)^n.
\end{equation*}
Uniqueness of base-$(d+1)$ expansions makes $e$ injective on $E(g)$.
Each nonzero difference has at most $n\lceil\log(d+1)\rceil$
distinct prime divisors. Among the first
$1+\binom{T}{2}n\lceil\log(d+1)\rceil$ primes there is therefore
a prime $r$ for which the residues $e(\mathbf a)\bmod r$ are distinct.

For each of these primes $r$, evaluate the circuit at
$X_i=Z^{(d+1)^{i-1}}$ modulo $Z^r-1$, reducing the exponents
modulo $r$. Choose an image with the most nonzero terms.
An injective map preserves all $|E(g)|$ terms. A collision gives
strictly fewer occupied residues, even before cancellations. The
chosen prime therefore separates the support. To recover $a_i$,
repeat the evaluation with the image of $X_i$ multiplied by a new
indeterminate $Y$. The coefficient at $Z^{e(\mathbf a)\bmod r}$ changes
from $g_{\mathbf a}$ to $g_{\mathbf a}Y^{a_i}$. Its degree in $Y$
gives $a_i$ in every characteristic.

The prime count in the proof of Lemma~\ref{lem:length-rational}
bounds the last prime by $\poly(T,n,d)$, so we can enumerate the
primes by trial division in polynomial time. Each gate
uses polynomials of $Z$-degree below $r$ and $Y$-degree bounded by
its formal degree. Thus all evaluations for the at most $nd$
factors take $\poly(T,n,s,d)$ field operations. Over $\Q$ the
proof of Lemma~\ref{lem:heights} applies with absolute value
replaced by the sum of the absolute values of the coefficients.
This norm is subadditive and submultiplicative, and reduction
modulo $Z^r-1$ cannot increase it. The same denominator bound
therefore gives coefficient bit lengths polynomial in $n,s,d,H$.
Over a fixed $\F_p$ each coefficient takes a constant number of
bits. Substituting the value of $T$ gives the claimed bounds.
\end{proof}

\Needspace{8\baselineskip}
\section*{Formal verification}
Theorem~\ref{thm:rational}, Theorem~\ref{thm:prime} and
Corollary~\ref{cor:expanded} have been verified in Lean~4.36.0.
The \texttt{Lean} directory contains the formal proofs and the verification log.
\par\noindent
\url{https://github.com/xuda-ye-math/Polynomial-Sparse-Factor}

\Needspace{6\baselineskip}
\section*{Declaration of AI use}
The author used GPT-6.3~Astra to develop the algorithms and their proofs,
prepare and review the manuscript, and assist with formal verification in Lean.
The author takes full responsibility for the paper.

\clearpage
\pdfbookmark[1]{References}{bibliography}
\bibliographystyle{plainnat}
\bibliography{references}

\begin{thebibliography}{20}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Belabas et~al.(2009)Belabas, van Hoeij, Kl{\"u}ners, and
  Steel]{BHKS09}
Karim Belabas, Mark van Hoeij, J{\"u}rgen Kl{\"u}ners, and Allan Steel.
\newblock Factoring polynomials over global fields.
\newblock \emph{Journal de th{\'e}orie des nombres de Bordeaux}, 21\penalty0
  (1):\penalty0 15--39, 2009.
\newblock \doi{10.5802/jtnb.655}.

\bibitem[Berlekamp(1967)]{Ber67}
E.~R. Berlekamp.
\newblock Factoring polynomials over finite fields.
\newblock \emph{Bell System Technical Journal}, 46\penalty0 (8):\penalty0
  1853--1859, 1967.
\newblock \doi{10.1002/j.1538-7305.1967.tb03174.x}.

\bibitem[Berlekamp(1970)]{Ber70}
E.~R. Berlekamp.
\newblock Factoring polynomials over large finite fields.
\newblock \emph{Mathematics of Computation}, 24\penalty0 (111):\penalty0
  713--735, 1970.
\newblock \doi{10.1090/S0025-5718-1970-0276200-X}.

\bibitem[Bhargava et~al.(2020)Bhargava, Saraf, and Volkovich]{BSV20}
Vishwas Bhargava, Shubhangi Saraf, and Ilya Volkovich.
\newblock Deterministic factorization of sparse polynomials with bounded
  individual degree.
\newblock \emph{Journal of the ACM}, 67\penalty0 (2):\penalty0 8:1--8:28, 2020.
\newblock \doi{10.1145/3365667}.
\newblock Theorem numbers refer to
  \href{https://arxiv.org/abs/1808.06655v1}{arXiv:1808.06655v1}.

\bibitem[Bhargava et~al.(2026)Bhargava, Hu, and Shaaban]{BHS26}
Vishwas Bhargava, Ivan Hu, and Ahmed Shaaban.
\newblock On sparsity gaps in symmetric polynomial factors, 2026.
\newblock \href{https://arxiv.org/abs/2612.07697v1}{arXiv:2612.07697v1}.

\bibitem[Bhattacharjee et~al.(2025)Bhattacharjee, Kumar, Ramanathan,
  Saptharishi, and Saraf]{BKRSS25}
Somnath Bhattacharjee, Mrinal Kumar, Varun Ramanathan, Ramprasad Saptharishi,
  and Shubhangi Saraf.
\newblock Deterministic factorization of constant-depth algebraic circuits in
  subexponential time.
\newblock In \emph{66th IEEE Annual Symposium on Foundations of Computer
  Science (FOCS)}, pages 684--709, 2025.
\newblock \doi{10.1109/FOCS63196.2025.00037}.
\newblock Theorem numbers refer to
  \href{https://arxiv.org/abs/2504.08063v2}{arXiv:2504.08063v2}.

\bibitem[Bhattacharjee et~al.(2026{\natexlab{a}})Bhattacharjee, Kothary, Rai,
  and Saraf]{BKRS26}
Somnath Bhattacharjee, Rishabh Kothary, Shanthanu~S. Rai, and Shubhangi Saraf.
\newblock Deterministic algorithms for low individual degree factors of sparse
  polynomials, 2026{\natexlab{a}}.
\newblock \href{https://arxiv.org/abs/2606.27293v1}{arXiv:2606.27293v1}.

\bibitem[Bhattacharjee et~al.(2026{\natexlab{b}})Bhattacharjee, Kumar, Rai,
  Ramanathan, Saptharishi, and Saraf]{BKRSST26}
Somnath Bhattacharjee, Mrinal Kumar, Shanthanu~S. Rai, Varun Ramanathan,
  Ramprasad Saptharishi, and Shubhangi Saraf.
\newblock Closure under factorization from a result of {Furstenberg}.
\newblock In \emph{Proceedings of the 58th Annual ACM Symposium on Theory of
  Computing (STOC)}, pages 174--185, 2026{\natexlab{b}}.
\newblock \doi{10.1145/3798129.3800738}.
\newblock Theorem numbers refer to
  \href{https://arxiv.org/abs/2506.23214v1}{arXiv:2506.23214v1}.

\bibitem[Chuyoon and Shpilka(2026)]{CS26}
Aminadav Chuyoon and Amir Shpilka.
\newblock On factorization of sparse polynomials of bounded individual degree.
\newblock In \emph{41st Computational Complexity Conference (CCC)}, volume 383
  of \emph{Leibniz International Proceedings in Informatics}, pages
  20:1--20:20, 2026.
\newblock \doi{10.4230/LIPIcs.CCC.2026.20}.
\newblock Theorem numbers refer to
  \href{https://arxiv.org/abs/2603.07589v1}{arXiv:2603.07589v1}.

\bibitem[Furstenberg(1967)]{Fur67}
Harry Furstenberg.
\newblock Algebraic functions over finite fields.
\newblock \emph{Journal of Algebra}, 7\penalty0 (2):\penalty0 271--277, 1967.
\newblock \doi{10.1016/0021-8693(67)90061-0}.

\bibitem[Gao(2003)]{Gao03}
Shuhong Gao.
\newblock Factoring multivariate polynomials via partial differential
  equations.
\newblock \emph{Mathematics of Computation}, 72\penalty0 (242):\penalty0
  801--822, 2003.
\newblock \doi{10.1090/S0025-5718-02-01428-X}.

\bibitem[Kaltofen(1989)]{Kal89}
Erich Kaltofen.
\newblock Factorization of polynomials given by straight-line programs.
\newblock In \emph{Randomness and Computation}, volume~5 of \emph{Advances in
  Computing Research}, pages 375--412. JAI Press, 1989.

\bibitem[Lecerf(2010)]{Lec10}
Gr{\'e}goire Lecerf.
\newblock New recombination algorithms for bivariate polynomial factorization
  based on {Hensel} lifting.
\newblock \emph{Applicable Algebra in Engineering, Communication and
  Computing}, 21\penalty0 (2):\penalty0 151--176, 2010.
\newblock \doi{10.1007/s00200-010-0121-5}.

\bibitem[Lenstra et~al.(1982)Lenstra, Lenstra, and Lov{\'a}sz]{LLL82}
A.~K. Lenstra, H.~W. Lenstra, Jr., and L.~Lov{\'a}sz.
\newblock Factoring polynomials with rational coefficients.
\newblock \emph{Mathematische Annalen}, 261\penalty0 (4):\penalty0 515--534,
  1982.
\newblock \doi{10.1007/BF01457454}.

\bibitem[Niederreiter(1993)]{Nie93}
Harald Niederreiter.
\newblock A new efficient factorization algorithm for polynomials over small
  finite fields.
\newblock \emph{Applicable Algebra in Engineering, Communication and
  Computing}, 4\penalty0 (2):\penalty0 81--87, 1993.
\newblock \doi{10.1007/BF01386831}.

\bibitem[Niederreiter(1994)]{Nie94}
Harald Niederreiter.
\newblock Factoring polynomials over finite fields using differential equations
  and normal bases.
\newblock \emph{Mathematics of Computation}, 62\penalty0 (206):\penalty0
  819--830, 1994.
\newblock \doi{10.1090/S0025-5718-1994-1216262-2}.

\bibitem[Oliveira(2015)]{Oliveira15}
Rafael Oliveira.
\newblock Factors of low individual degree polynomials.
\newblock In \emph{30th Conference on Computational Complexity (CCC)},
  volume~33 of \emph{Leibniz International Proceedings in Informatics}, pages
  198--216, 2015.
\newblock \doi{10.4230/LIPIcs.CCC.2015.198}.

\bibitem[Shpilka and Volkovich(2010)]{SV10}
Amir Shpilka and Ilya Volkovich.
\newblock On the relation between polynomial identity testing and finding
  variable disjoint factors.
\newblock In \emph{Automata, Languages and Programming (ICALP)}, pages
  408--419, 2010.
\newblock \doi{10.1007/978-3-642-14165-2_35}.

\bibitem[Volkovich(2017)]{Vol17}
Ilya Volkovich.
\newblock On some computations on sparse polynomials.
\newblock In \emph{Approximation, Randomization, and Combinatorial
  Optimization. Algorithms and Techniques (APPROX/RANDOM)}, volume~81 of
  \emph{Leibniz International Proceedings in Informatics}, pages 48:1--48:21,
  2017.
\newblock \doi{10.4230/LIPIcs.APPROX-RANDOM.2017.48}.

\bibitem[von~zur Gathen and Kaltofen(1985)]{GK85}
Joachim von~zur Gathen and Erich Kaltofen.
\newblock Factoring sparse multivariate polynomials.
\newblock \emph{Journal of Computer and System Sciences}, 31\penalty0
  (2):\penalty0 265--287, 1985.
\newblock \doi{10.1016/0022-0000(85)90044-3}.

\end{thebibliography}
\end{document}